\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Every Hyperplane Slice Through a Cube's Center Satisfies the Sharp Slicing Conjecture},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Sharp slicing for hyperplane sections of cubes]{Every Hyperplane Slice Through a Cube's Center Satisfies the Sharp Slicing Conjecture}
\author{Dave Goel}
\subjclass[2020]{Primary 52A23; Secondary 52A40, 60E15, 68V05}
\keywords{slicing problem, isotropic constant, hyperplane sections of the cube, symmetric polytopes with few facets, covariance, sums of independent uniform random variables, computer-assisted proof}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25675736}{December 27, 2026, 04:35 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/GXCJV.TMJBD}{mathpreprints.org/GXCJV.TMJBD}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
The sharp slicing conjecture for origin-symmetric convex bodies states that no such body has a larger isotropic constant than the cube, that is, $L_K\le1/\sqrt{12}$. We prove this bound for every central hyperplane section of a cube, in every dimension $n\ge1$ of the section and for every direction of the normal. Equality holds exactly when the section is a parallelepiped. This happens precisely when one coordinate of the normal, measured along the axes of the cube, is in absolute value at least the sum of the absolute values of the others. Equivalently, every origin-symmetric polytope of dimension $n$ with at most $2n+2$ facets satisfies the bound, again with equality exactly for parallelepipeds.
We treat the section as an $n$-dimensional cube from which a hyperplane and its reflection cut off two opposite caps. We estimate how much these caps contribute to the trace of the covariance matrix, and we keep the variances in a few chosen directions when we bound its determinant. A Fourier comparison handles sums with small coefficients, and a random radius in three dimensions handles larger ones. The proof is computer-assisted. It includes finite checks in exact rational arithmetic, specified in full in the paper. For central sections of arbitrary codimension the bound is equivalent to the full conjecture and remains open.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/GXCJV.TMJBD}{mathpreprints.org/GXCJV.TMJBD} and \href{https://github.com/david44hello/paper_cube_hyperplane_sections_slicing/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-27, 04:35 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25675736}{doi:10.5281/zenodo.25675736} (latest \href{https://doi.org/10.5281/zenodo.25675735}{25675735}) \textperiodcentered{} \href{https://github.com/david44hello/paper_cube_hyperplane_sections_slicing/tree/v1}{GitHub v1}
\item \textbf{2026-12-28, 00:05 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25700700}{doi:10.5281/zenodo.25700700} \textperiodcentered{} \href{https://github.com/david44hello/paper_cube_hyperplane_sections_slicing/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright\urlstyle{same}\mathchardef\UrlBigBreakPenalty=10000 Lean source link (when available):\\\url{https://github.com/david44hello/paper_cube_hyperplane_sections_slicing/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and result}\label{sec:intro}

For a convex body $K$ of dimension $n\ge1$ write $|K|$ for its volume, $U_K$ for its uniform probability law, and $\Cov(U_K)$ for the covariance matrix of a random point with this law. The isotropic constant of $K$ is
\[
 L_K=\left(\frac{\det\Cov(U_K)}{|K|^2}\right)^{1/(2n)}.
\]
Volumes and covariance determinants are taken in the affine span of $K$. For a vector $a$ we write $|a|$ for its Euclidean length. The isotropic constant does not change under invertible affine maps, and for a cube of any dimension it equals $1/\sqrt{12}$. The sharp slicing conjecture for symmetric bodies states that no origin-symmetric convex body has a larger isotropic constant than the cube, that is, $L_K\le1/\sqrt{12}$ whenever $K=-K$, see Fradelizi and Mar\'in Sola \cite[Conjecture~1]{FMS}. We prove this for all sections of cubes by hyperplanes through the center. For $a\ne0$ let $a^\perp$ be the hyperplane of all $x$ with $\langle a,x\rangle=0$.

\begin{theorem}\label{th:main}
Let $n\ge1$. For every nonzero vector $a\in\R^{n+1}$ the section $K=[-1,1]^{n+1}\cap a^\perp$ satisfies
\[
 |K|^2\ge12^n\det\Cov(U_K),
\]
that is, $L_K\le1/\sqrt{12}$.
Equality holds if and only if $2\max_i|a_i|\ge\sum_i|a_i|$, equivalently if and only if $K$ is a parallelepiped.
\end{theorem}

Here a parallelepiped is a segment for $n=1$ and a parallelogram for $n=2$. For example, the inequality is strict for the section perpendicular to the main diagonal $(1,\ldots,1)$ whenever $n\ge2$. The theorem has an equivalent form for polytopes with few facets.

\begin{corollary}\label{cor:facets}
If $P=-P$ is an $n$-dimensional polytope with at most $2n+2$ facets, then $L_P\le1/\sqrt{12}$, with equality precisely for parallelepipeds.
\end{corollary}
\begin{proof}
Write the facet inequalities as $|\langle v_i,x\rangle|\le1$, appending a zero vector if necessary to obtain $n+1$ vectors. They span $\R^n$ by boundedness. The injective map $x\mapsto(\langle v_i,x\rangle)_i$ takes $P$ onto the central section of the cube by its range, a hyperplane. Use linear invariance. Conversely a hyperplane section has at most $2n+2$ facets.
\end{proof}

\paragraph{Outline of the proof.}
We work with the equivalent logarithmic gap, with natural logarithms,
\[
 G(K)=2\log|K|-n\log12-\log\det\Cov(U_K)=-2n\log(\sqrt{12}\,L_K).
\]
Thus the theorem says that $G(K)\ge0$. Eliminating the largest coordinate of the normal turns the section into an $n$-dimensional cube from which two opposite caps are removed. If the caps are empty, the section is a parallelepiped and $G(K)=0$. Otherwise we show $G(K)>0$. Section~\ref{sec:setup} contains the common estimates and divides the proof into cases. Section~\ref{sec:cap} bounds the trace of a single cap from below and settles the case of a large first coordinate. In Section~\ref{sec:slab} all coefficients after the first are small in proportion to their Euclidean length, and we compare Fourier transforms with a signed correction of the Gaussian. Section~\ref{sec:tails} treats well separated coordinates and small remaining variance. Section~\ref{sec:interval} uses an interval with a moving midpoint in the first two coordinates, and Section~\ref{sec:large} treats the case of three large coordinates. The last two sections represent the sum of the remaining terms by a random radius in $\R^3$. Section~\ref{sec:large} uses only bounds for five of its moments. Section~\ref{sec:interval} also uses bounds for the characteristic function of the sum at finitely many frequencies and for its density.

\paragraph{Computer assistance.}
The proof is computer-assisted. It includes finite checks in exact rational arithmetic, specified in full in the paper. The rational solutions that we found for Sections~\ref{sec:interval} and~\ref{sec:large} are not printed. They can be recomputed as described there. The checks stand in the following places.
\begin{itemize}
\item Section~\ref{sec:slab}: rational interval bounds for integrals over a fixed grid, for one short range and $76$ cells of slab widths.
\item Section~\ref{sec:tails}: an explicit inequality in two variables on a rectangle that is divided into $4629$ smaller ones, and positivity of polynomials on three boxes that are divided into $66$, $26$ and $177$ smaller ones.
\item Section~\ref{sec:interval}: $744$ linear programs, one for each corner of the $186$ rectangles listed in Appendix~\ref{app:intervaldata}.
\item Section~\ref{sec:large}: systems of linear inequalities on the boxes of a subdivision. Our run used $613$ boxes. The subdivision can vary.
\end{itemize}
Sections~\ref{sec:setup} and~\ref{sec:cap} use no such checks.

\paragraph{What was known and what is new.}
In the plane, Bisztriczky and B\"or\"oczky \cite{BB} proved the bound $L_K\le1/\sqrt{12}$ for all origin-symmetric convex bodies, and Meckes \cite[Corollary~2.10]{Meckes} generalized their result, see \cite[p.~4]{FMS}. This settles a few sections of our theorem. For $n=1$ the section is a segment. For $n\ge2$ and a normal with at most three nonzero entries, one can put all of them in the first three positions. The section is then a product of a symmetric planar section and an $(n-2)$-cube, and the bound follows from the planar case by additivity of $G$. In every dimension, Kipp \cite[Proposition~6.1]{Kipp} proved the sharp bound, with equality exactly for parallelepipeds, for zonotopes with at most $n+1$ generators. These are the linear images of a cube of dimension $n+1$, while we treat its intersections with hyperplanes. For $n\ge3$ neither class contains the other. The section perpendicular to $(1,1,1,1,0,\ldots,0)$ has triangular faces and is not a zonotope, and a zonotope with $n+1$ generators in general position has $n(n+1)>2n+2$ facets.

In \cite{Sections} we proved strict inequality with an explicit gap for central sections of the cube of every positive codimension, under a condition on the direction. It suffices that the projection of each coordinate vector onto the normal space has squared length at most $.006$, or that these squared lengths are at most $1/4$ and the sum of their squares is at most $2\cdot10^{-6}$ times the codimension. For a hyperplane with normal $a$ the first condition says that $a_i^2\le.006\,|a|^2$ for all $i$. The present theorem has no condition on the normal and characterizes equality, but it concerns codimension one and gives no explicit gap. The reduction from polytopes to sections, the bound of the logarithmic determinant by the trace and weights vanishing on the faces of the cube also occur there. Here we treat all hyperplanes, using the signed Fourier comparison in Section~\ref{sec:slab}, the tail estimates in Section~\ref{sec:tails} and the three-coordinate comparison in Section~\ref{sec:large}.

Our proof uses two known facts on sums of independent uniform variables, Ball's bound for the density \cite{Ball} and the moment comparison of Lata\l a and Oleszkiewicz \cite{LO}. We include proofs of both. For the first we follow the transport proof of Melbourne and Roberto \cite{Transport}. The conjecture for all symmetric bodies, which is equivalent to the same bound for central sections of cubes of every codimension \cite{Sections}, remains open.

\section{The graph representation and three estimates}\label{sec:setup}

Write $A\ge B\ge C\ge |a_4|\ge\cdots$ for the absolute normal entries, after reflection and permutation. Missing entries are zero. Eliminating the first coordinate gives the body
\[
 [-1,1]^n\cap\{x:\big|\textstyle\sum_{i=1}^n |a_{i+1}|x_i\big|\le A\},
\]
where $|a_1|=A$, $|a_2|=B$ and $|a_3|=C$ when present.
The inverse map from the graph coordinates onto the section is a linear isomorphism.
The graph map multiplies volume by $|a|/A$, the square root of its Gram determinant, and the covariance determinant by the square of this factor. Hence $G$ is unchanged.
If $A$ is at least the sum of the remaining entries, the body is a full cube and $G=0$. Otherwise both caps have positive volume. We call this an active cut.
For an active cut $B,C>0$ and we put
\begin{equation}\label{eq:parameters}
 \sigma^2=\tfrac13\sum_{i\ge3}a_i^2,\qquad
 c=C/\sigma,\qquad s=(A-B)/\sigma,\qquad d=2B/\sigma,\qquad u=s+d .
\end{equation}
In particular $d\ge2c$. Here $\sigma$ is the standard deviation of the linear form $\sum_{i\ge3}|a_i|U_i$ in independent uniform variables $U_i$ on $[-1,1]$.

\subsection{The cases of the proof}
The estimates of the later sections combine as follows.

\begin{proof}[Proof of Theorem~\ref{th:main} from the estimates below]
Use the graph representation above and the parameters in \eqref{eq:parameters}. In the inactive case $K$ is a parallelepiped and $G(K)=0$. For an active cut we show $G(K)>0$. If $A^2\ge2(B^2+3\sigma^2)$, use Proposition~\ref{prop:cap}. From now on let $A^2<2(B^2+3\sigma^2)$. Proposition~\ref{prop:slab} handles $d^2\le24/7$. If $d^2>24/7$, use Proposition~\ref{prop:low} for $u\ge5$ and Proposition~\ref{prop:overlap} for $u<5$ and $s\ge25/14$. In the remaining range $0\le s<25/14<1.79$, $d>\sqrt{24/7}>1.85$ and $u<5$. If $c\le.8$ or both $c\le1.05$ and $s\le.8$, apply Proposition~\ref{prop:interval}. Otherwise apply Proposition~\ref{prop:large}. This gives strictness. Since every parallelepiped has the isotropic constant of the cube, the geometric characterization follows as well.
\end{proof}

\subsection{Retaining selected variances}
Let $X$ be uniform on the $n$-cube and let $E$ be the excluded event, symmetric about zero. Write $p=1-\Prb(E)>0$, $W=3|X|^2-n$ and $H_i=3\langle v_i,X\rangle^2-1$ for an orthonormal family $(v_i)$. Let $K$ be the cube without $E$. For any $p_*>0$, any $g_i>-1$, which we call gains, and any real $K_*$ that satisfies the second line, we have
\begin{equation}\label{eq:tan}
 \begin{aligned}
 pG(K)&\ge K_*p-2p_*+\E[(W+\textstyle\sum_i g_i H_i)\one_E],\\
 K_*&\le 2+\log\left(p_*^2\textstyle\prod_i(1+g_i)\right)-\textstyle\sum_i g_i .
 \end{aligned}
\end{equation}
Indeed $G(K)=2\log p-\log\det(3\Cov(U_K))$. Complete the family to a basis, taking zero gains on the added directions. Three times the conditional variance on axis $v_i$ is $1-\E[H_i\one_E]/p$. Use Hadamard's inequality, the tangent of minus log at $1/(1+g_i)$ for each variance and the tangent of $2p\log p$ at $p_*$.

\subsection{Five moments of a random radius}
Let $Z=\sum_i d_i U_i$, for independent uniform coordinates on $[-1,1]$ and nonnegative lengths with $\sum_i d_i^2=3t^2>0$. Take independent uniform unit vectors in $\R^3$, multiply by the corresponding lengths and denote the norm of the sum by $R$. For this passage from uniform variables to the sphere see Chasapis, K\"onig and Tkocz \cite[(1) and Lemma~3]{CKT}, and also \cite[p.~3]{MR}. Then $R>0$ almost surely and, conditionally on $R$, its first projection is uniform on $[-R,R]$. This projection has the law of $Z$. For $x=R/t$,
\begin{equation}\label{eq:five}
 \E x^{-1}\le.8165,\qquad \E x\ge1.5957,\qquad
 \E x^2=3,\qquad \E x^3\le6.3831,\qquad \E x^4\le15 .
\end{equation}
Indeed $\E[1/R]=2 f_Z(0)$ by monotone convergence of the density from the right. Ball's cube slicing theorem \cite{Ball}, in the unit-side normalization of \cite[Theorem~1]{MR}, gives $f_Z(0)\le\sqrt2/(2\sqrt3\,t)$ by scaling. For one summand this follows directly. Here and throughout we take standard deviations nonnegative. For the even moments use $\E Z^2=t^2$ and $\E Z^4\le3t^4$, by expanding the independent moments.

The odd moments follow from the sharp moment comparisons for sums of uniforms by Lata\l a and Oleszkiewicz \cite[Theorem~1]{LO}. Here is a direct proof. On adding a vector of length $w$ in a uniform direction to a vector of length $l$, the first and third moments of the resulting norm are
\[
 \begin{cases}
 l+w^2/(3l),\quad l^3+2lw^2+w^4/(5l),& w\le l,\\
 w+l^2/(3w),\quad w^3+2wl^2+l^4/(5w),& w\ge l .
 \end{cases}
\]
Integrate the appropriate power of $(l^2+w^2+2lwv)^{1/2}$ with $v$ uniform on $[-1,1]$ and use continuity at zero. As functions of $w^2$ the first is concave and the second convex. The slopes match at $w=l$, and on $w>l$ the second derivatives are $(l^2-w^2)/(4w^5)$ and $3/(4w)-l^2/(2w^3)+3l^4/(20w^5)$ respectively. Replace each length by the independent radius of a centered rotationally invariant Gaussian with the same expected squared length. Conditioning on the remaining vectors and using Jensen at each step gives $\E x\ge2\sqrt{2/\pi}$ and $\E x^3\le4\sqrt{8/\pi}$ from the Gaussian projection. The stated decimals follow from $3.14159<\pi<3.14160$.

\paragraph{The density estimate.}
Here is a proof of the bound for $f_Z(0)$ used above.
Write $D_2=(\sum d_i^2)^{1/2}=\sqrt3\,t$ and $b_i=d_i/D_2$, omitting zero lengths.
If some $b_i\ge1/\sqrt2$, conditioning on all other coordinates gives
$f_Z\le1/(\sqrt2 D_2)$. Otherwise, with $\operatorname{sinc} x=\sin(x)/x$ extended by continuity, use Ball's integral inequality
\[
 \int_{\R}|\operatorname{sinc}(\pi x)|^{2s}\,dx\le 1/\sqrt{s}\qquad(s\ge1).
\]
For the density of $Z/(2D_2)$, Fourier inversion in cycles and H\"older with exponents $1/b_i^2$ give the bound
\[
 \int_{\R}\prod_i |\operatorname{sinc}(\pi b_i x)|\,dx
 \le \prod_i \left(\frac{1}{b_i\sqrt{1/(2b_i^2)}}\right)^{b_i^2}=\sqrt2.
\]
Rescaling gives the same density bound as before.

Here is the transport proof of the integral inequality following Melbourne and Roberto \cite[\S3.1]{Transport}. The step with the sine product on $(0,1)$ goes back to Nazarov and Podkorytov \cite{NP}, as they note.
Put $g(x)=\operatorname{sinc}^2(\pi x)$ and $f(x)=e^{-\pi x^2}$. Both have integral one, by Plancherel for the unit interval and the Gaussian integral.
The increasing map $T$ defined by $\int_0^{T(x)}f=\int_0^x g$ is odd and satisfies $g=f(T)T'$. We show $T'\le1$. For $0\le x\le1$ the sine product gives $g(x)\le e^{-\pi^2 x^2/3}\le f(x)$, so $T(x)\le x$ and $g(x)\le f(T(x))$. For $x>1$ with $g(x)>0$ put $y=1/g(x)$ and $v=\sqrt{\log y/\pi}$. Then $y\ge4.5^2$ by the elementary side lobe bound proved in Section~\ref{sec:slab}. With $k=\lceil x\rceil\ge2$,
\[
 \int_x^\infty g\ge\sum_{j=k}^\infty\frac{1}{2\pi^2(j+1)^2}
 \ge\frac1{3\pi^2 k}\ge\frac1{6\pi\sqrt y}
 \ge\frac{1}{2\pi v y}\ge\int_v^\infty f .
\]
Use $\int_j^{j+1}\sin^2(\pi u)\,du=1/2$, $j/(j+1)\ge2/3$,
$k\le2x\le2\sqrt y/\pi$, $y\log y\ge9\pi$, and integrate $u f(u)/v$ for the last bound. Thus $T(x)\le v$ and $g(x)=f(v)\le f(T(x))$. At zeros of $g$ the derivative vanishes. Consequently $\int g^s\le\int g\, f(T)^{s-1}=\int f^s=1/\sqrt s$.

\subsection{The error in a trace comparison}
With the same $Z$, let $D=\max_i d_i$, $W_U=\sum_i(3U_i^2-1)$ and
\[
 H(v)=\E[W_U(Z-v)_+^2]-.8\E[Z(Z-v)_+] .
\]
This function is odd. For $v\ge0$ it satisfies
\begin{equation}\label{eq:traceerror}
 0\le-H(v)\le\frac{D^2}{10}\,v f_Z(v)
       \max\{1/3,(1-v^2/D^2)_+^2\}.
\end{equation}
At a discontinuous endpoint of the density the left side is zero. Write $w_i=1-U_i^2$. Using $(1-x^2)'=-2x$ and $((1-x^2)^2)''=4(3x^2-1)$ on each coordinate line gives
\[
 H(v)=\tfrac12\sum_i d_i^2\E[w_i(1/5-U_i^2)\one_{\{Z>v\}}]
 =-\tfrac1{10} f_Z(v)\sum_i d_i^3\E[U_i w_i^2\mid Z=v] .
\]
The last equality uses $(x(1-x^2)^2)'=5(1-x^2)(1/5-x^2)$. The weighted densities are continuous because the weights vanish at the endpoints in the indicated coordinate. Reflection gives oddness.

Omit zero lengths. For each $i$ the remaining sum has an even unimodal density, a mixture of uniforms on $[-r,r]$, unless there is only one summand. For a fixed $r>0$ put $a=v/d_i$, $b=r/d_i$. After cancellation by oddness, the unnormalized slice integrals of $U_i w_i^2$ and $U_i$ have the same positive factor times the integrals of $x(1-x^2)^2$ and $x$ over
$[|a-b|,\min(1,a+b)]$. If empty or degenerate, both vanish. Otherwise their ratio is at most $1/3$ when the upper endpoint is one, by integrating in $x^2$. In the other case the ratio is
\[
 (1-a^2-b^2)^2+\tfrac43a^2b^2 .
\]
This is convex in $b^2$ up to $(1-a)^2$, so use its values at $b=0$ and $b=1-a$. A single summand uses $U_i=v/d_i$ directly. Thus the unnormalized inequality holds under mixing in $r$. All the conditional first moments are nonnegative. Use $d_i\le D$ and $\sum_i d_i\E[U_i\mid Z=v]=v$ to get \eqref{eq:traceerror}. In applications we use
\[
 v f_Z(v)\le\min\{1/2,\ .40825v/t,\ 3t^2/(2v^2)\}\quad(v>0),
\]
by monotonicity of the density, its bound at zero and integration of $x^2 f_Z(x)$ on $[-v,v]$.

\section{The trace of a cube cap}\label{sec:cap}

The effect of removing two opposite caps can be estimated on just one
of them. We integrate in one coordinate at a time. Above the largest
individual length, all the resulting density derivatives have the same
sign, and Cauchy's inequality gives a lower bound for the trace.

\begin{lemma}\label{lem:cap}
Let $X$ be uniform on $[-1,1]^n$, $W=3|X|^2-n$ and $Z=\sum_i b_i X_i$
with $b\ne0$. If $z\ge\max_i|b_i|$, then
\begin{equation}\label{eq:cap-bound}
 \E[W\one_{\{Z>z\}}]\ge \frac{z^2}{|b|^2}\Prb(Z>z).
\end{equation}
\end{lemma}

\begin{proof}
By reflection and independence we may take $b_i>0$.
Assume $z<\sum_i b_i$, since otherwise the cap is empty.
First suppose there are at least three terms. Let $f$ be the density of
$Z$ and $f_i$ that of $Z-b_iX_i$. The latter is even and unimodal, and
is Lipschitz as a convolution of at least two uniform densities.
Consequently
\[
 H_i=-f_i'(z-b_iX_i)\ge0\quad\text{almost surely},\qquad
 \E H_i=-f'(z)
\]
by $z\ge b_i$ and bounded convergence. Write $w_i=1-X_i^2$. Then
\begin{equation}\label{eq:cap-id}
 \begin{aligned}
 zf(z)&=\sum_i b_i\E[X_i f_i(z-b_iX_i)]
       =\tfrac12\sum_i b_i^2\E[w_i H_i],\\
 \E[W\one_{\{Z>z\}}]&=\sum_i b_i\E[X_iw_i f_i(z-b_iX_i)]
       =\tfrac14\sum_i b_i^2\E[w_i^2 H_i].
 \end{aligned}
\end{equation}
The first line computes the density weighted by $Z$, using continuous
versions, then integrates by parts with $(1-x^2)'=-2x$.
For the second line integrate $(x(1-x^2))'=1-3x^2$ against the survival
function of $Z-b_iX_i$ at $z-b_i x$, and use
$((1-x^2)^2)'=-4x(1-x^2)$. All boundary terms vanish. Cauchy's
inequality now gives
\[
 z^2f(z)^2\le |b|^2(-f'(z))\,\E[W\one_{\{Z>z\}}],
\]
so $-f'(z)>0$. By log concavity,
$f(z+t)\le f(z)\exp(t f'(z)/f(z))$ for $t\ge0$, whence
$\Prb(Z>z)\le f(z)^2/(-f'(z))$. This proves \eqref{eq:cap-bound}.
For two terms add an independent $\varepsilon X_3$ with
$0<\varepsilon<z$ and let $\varepsilon\downarrow0$. Bounded convergence
applies, and $3X_3^2-1$ has mean zero. One term gives an empty cap.
\end{proof}

\begin{proposition}\label{prop:cap}
Put $3\sigma^2=\sum_{i\ge3}a_i^2$ also for inactive cuts.
If $A^2\ge2(B^2+3\sigma^2)$, then $G(K)\ge0$, strictly for an active cut.
\end{proposition}

\begin{proof}
Eliminating $A$ gives two opposite caps at threshold $A$ with
$|b|^2=B^2+3\sigma^2$. When this vanishes the section is a cube.
Otherwise, with $E$ the union of the caps and $p=1-\Prb(E)$, the lemma
and the determinant bound by the trace give
\[
 pG(K)\ge 2p\log p+\E[W\one_E]\ge 2(p\log p+1-p).
\]
This is positive if $p<1$. If $p=1$ the graph is a linear image of
the entire cube and $G(K)=0$.
\end{proof}

\begin{remark}
The same proof applies to a cube from which finitely many opposite pairs
of caps are removed, provided the caps are disjoint up to null sets and
each satisfies $z^2\ge2|b|^2$ with $z>0$. Indeed the trace bounds then
add, and the retained set is centrally symmetric.
\end{remark}

\section{A slab with small residual weights}\label{sec:slab}
\begin{proposition}\label{prop:slab}
Suppose the cut is active and $d^2\le24/7$ in \eqref{eq:parameters}.
Then $G>0$.
\end{proposition}

From the next subsection on, the letters $c$, $d$ and the function $s(\cdot)$ have a new meaning that is valid only in this section.
Put $R^2=\sum_{i\ge3}a_i^2$. Define
\[
 z=\sqrt3 A/\sqrt{B^2+R^2},\quad m=B^2/(B^2+R^2),\quad M=2/9.
\]
Here $m\le M$ by the hypothesis. For $z\ge\sqrt6$ use Section~\ref{sec:cap}. We prove $G>0$ for $0<z\le2.45$. Here $m\le\min(M,z^2/3)$ by ordering, and the sum of the absolute coefficients after $A$ divided by $\sqrt{B^2+R^2}$ is at least $1/\sqrt m>z/\sqrt3$. Thus the graph cut is active. The proof compares the slab with a standard Gaussian cut at the same threshold, retaining the signs of the fourth-order corrections to both mass and trace.

\subsection{A slab and a Gaussian comparison}

Divide all lengths after $A$ by $\sqrt{B^2+R^2}$ to get the unit vector $c$. Use independent uniforms $X_i$ on $[-\sqrt3,\sqrt3]$, $T=c^\top X$ of density $f$, and write $n=\dim X$. Eliminating the first coordinate gives the section up to linear isomorphism as the cube clipped by $|T|\le z$. Put
\[
 p=\Prb(|T|\le z),\quad p q=\E[T^2\one_{|T|\le z}],\quad
 pD=\E[(n-|X|^2)\one_{|T|\le z}].
\]
In an orthonormal basis starting with $c$ keep the variance $q$ and use the logarithmic trace bound on the remaining directions. Hadamard and affine invariance give
\[
 G\ge 2\log p-\log q-1+q+D .
\]

For a standard Gaussian with density $\varphi$ let $p_0,q_0$ be the corresponding probability and conditional variance. Define
\[
 \begin{gathered}
 v=z^2,\quad d=1-q_0=2z\varphi(z)/p_0,\quad w=vd/q_0,\\
 \alpha=2+.6d,\qquad F=2\log p_0-\log q_0-.6d .
 \end{gathered}
\]
Both $d$ and $w$ decrease, since $1/d=\int_0^1 e^{v(1-x^2)/2}dx=\sum_{j\ge0}v^j/(2j+1)!!$ and $w=v/(1/d-1)$. Also $F$ decreases to zero. Indeed
\[
 q_0'=\frac d z(v-q_0)>0,\qquad
 F'=\frac d z[2-(1/q_0-.6)(v-q_0)] .
\]
With $r=q_0$, the function $v(r)$ satisfies $v'=2v/((1-r)(v-r))$ and $v>r$. Compare it to $B_0(r)=3r(5-r)/(5-3r)$. The right side of the differential equation decreases in $v$ and at $B_0$ exceeds $B_0'$ by
$3(10r^2+6r^3)/(5(1-r)(5-3r)^2)>0$.
Both tend to zero at zero. Thus $v-B_0$ cannot be negative on any interval or touch zero in the interior, giving $F'<0$. Its limit follows from $p_0,q_0\to1$.

By $\log(p/p_0)\ge (p-p_0)/p$ and the tangent of $-\log q-1+q$ at $q_0$,
\begin{equation}\label{eq:slab2}
 pG\ge pF+\alpha(p-p_0)-\frac{w}{z^2}(pq-p_0q_0)+pD-.8z\varphi(z).
\end{equation}

\subsection{Retaining the Fourier signs}

Put $\delta=\sum_i c_i^4\le m$, $u_i=\sqrt3 c_i t$, $\gamma=e^{-t^2/2}$ and $s(u)=\sin u/u$ with $s(0)=1$. Define
\[
 \begin{aligned}
 \Phi(t)&=\prod_i s(u_i),\qquad H(u)=s(u)+3s''(u)+.4u s'(u),\\
 E(t)&=\sum_i H(u_i)\prod_{j\ne i}s(u_j),\\
 P(t)&=\Phi(t)-\gamma(1-\delta t^4/20),\qquad Q(t)=E(t)-(6/175)\delta t^4\gamma.
 \end{aligned}
\]
The Fourier transform (with positive sign in the exponent) of the law of $T$ is $\Phi$. Weighting by $n-|X|^2$ instead gives $-.4t\Phi'+E$. The inverse transform of $-.4t\Phi'$ is $.4(x f(x))'$ by integration by parts. Hence $pD=.8z f(z)$ plus the inverse transform of $E$ integrated over $[-z,z]$. There are at least five nonzero coefficients since $m\le 2/9$, so the products, derivatives and interval integrals used here are absolutely integrable at infinity, using bounded $u s'(u)$ and decay of the unaltered factors. Fourier inversion gives the continuous densities.

For Hermite polynomials $H_j$ defined by $\varphi^{(j)}=(-1)^jH_j\varphi$, the signed comparison density is $f_*=\varphi(1-\delta H_4/20)$. Integrating $f_*-\varphi$ and $x^2(f_*-\varphi)$ over the interval gives respectively
\[
 \tfrac{\delta}{10}z\varphi(z)(v-3),\qquad
 \tfrac{\delta}{10}z\varphi(z)(v^2-v),
\]
where we used $x^2H_4=H_6+9H_4+12H_2$. Integrating the inverse transform of $(6/175)\delta t^4\gamma$ on the same interval gives $-(12/175)\delta H_3(z)\varphi(z)$. Thus \eqref{eq:slab2} becomes
\begin{equation}\label{eq:slab3}
 \begin{aligned}
 pG&\ge pF+p_0\frac{\delta d}{20}S(v)+
      \frac2\pi\int_0^\infty [K(zt)P(t)+\sin(zt)Q(t)]\,\frac{dt}{t},           \\
 S(v)&=(46/35+.6d)(v-3)-w(v-1)-.4(v^2-6v+3),\\
 K(y)&=(\alpha-w+2w/y^2)\sin y+(.4y-2w/y)\cos y .
 \end{aligned}
\end{equation}
Indeed $K(y)=y\int_0^1(\alpha-wx^2)\cos(yx)\,dx+.4y\cos y$, combining the interval, second moment and endpoint multipliers. Since $0<w\le3<2\alpha$, $|K(y)|\le3y$ for $y\ge0$.

\subsection{Central envelopes}

Let $b=3.84$. Use a cap $m\le L$ with $L=M$ in general and $L=M/2$ when $z\le.55$. For $0\le t\le b$ put
\[
 x=Lt^2,\qquad V=Lt^4/20,\qquad
 K_0=1+\frac4{21}x+\frac{3x^2}{70(1-.304x)} .
\]
Here $3x<\pi^2$, $.304x<1$, $x^2<12$. By the sine product, the coefficients of $-\log s(\sqrt{3y})-y/2$ starting at degree two are positive with successive ratios at most $3/\pi^2<.304$. The first three terms are $y^2/20+y^3/105+3y^4/1400$. Apply this at $y=c_i^2t^2$, using $\sum c_i^6\ge\delta^2$, to get
\[
 \delta t^4/20+\delta^2t^6/105\le -\log(\Phi/\gamma)\le K_0\delta t^4/20 .
\]
It follows that
\begin{equation}\label{eq:slab4}
 -\frac{(K_0-1)^2}{K_0(K_0+1)}
 \le P/\gamma\le (e^{-V-L^2t^6/105}-1+V)_+.
\end{equation}
For the first inequality maximize $1-a-e^{-K_0a}$ over $a\ge0$ and use $\log K_0\ge2(K_0-1)/(K_0+1)$. For the second maximize $e^{-a-\lambda a^2}-1+a$ on $0\le a\le V$ with $\lambda=400/(105t^2)$. Its derivative is $1-(1+2\lambda a)e^{-a-\lambda a^2}$. The subtracted quantity starts at one with strictly decreasing logarithmic derivative. The maximum is therefore at an endpoint. Both bounding magnitudes in \eqref{eq:slab4} are nondecreasing in $t$ since $V$ increases and $\lambda$ decreases. Use limits at zero.

Four integrations by parts give
\[
 H(u)=\frac{u^4}{240}\int_{-1}^1(1-v^2)^3\cos(uv)\,dv .
\]
The normalized weight in this integral has second and fourth moments $1/9,1/33$. At $y=c_i^2t^2$ the ratio $e^{y/2}H(u_i)/(2u_i^4/525)$ is between $1+y/3$ and $B(x)=e^{x/2}(1-x/6+x^2/88)$. Indeed use the quadratic and quartic cosine bounds, $e^{y/2}(1-y/6)\ge 1+y/3$ by retaining the cubic exponential polynomial and $y^2<12$, and monotonicity of $B$. Consequently
\begin{equation}\label{eq:slab5}
 (1+\delta t^2/3)e^{-(K_0\delta-\delta^2)t^4/20}
 \le \frac{E(t)}{(6/175)\delta t^4\gamma}
 \le B(x)e^{-(\delta-L^2)_+t^4/20}.
\end{equation}
Use the weighted mean with weights $c_i^4/\delta$ of these ratios times the normalized sinc products omitting $i$. The omitted product is at most $\exp(-(\delta-c_i^4)t^4/20)$ and at least $\exp(-K_0\delta t^4/20+y^2/20)$. For the lower estimate apply Jensen to the convex increasing function $(1+y/3)e^{y^2/20}$, using $\sum c_i^6/\delta\ge\delta$.

\subsection{Outer envelopes}

For all real $u$,
\[
 |H(u)|\le\min(.026u^2,.65),\qquad
 |s(u)|\le 1/\max(4.5,|u|)\quad(|u|\ge\pi).
\]
To see the first bound, put $y=u^2\le25$. In the cosine integral above the degree-six lower polynomial gives the normalized factor $1-y/18+y^2/792-y^3/61776$, decreasing and positive up to 25. For the upper bound on $H(u)/u^2$, the degree-eight polynomial gives $2/525$ times
\[
 y-y^2/18+y^3/792-y^4/61776+y^5/7413120.
\]
Its six degree-five Bernstein coefficients on $[0,25]$ are at most $6.6$ by substitution. For coefficients $b_j$ in powers of $y$ these are $\sum_{j\le i}b_j25^j\binom ij/\binom5j$. For $y>25$ the sine and cosine coefficients of $H$ are $-2.4/u+6/u^3$ and $.4-6/u^2$. The sum of their squares is $.16+.96/y+7.2/y^2+36/y^3<.65^2$. For the bound on sinc the first maximum of $|s|$ after $\pi$ occurs at the solution to $\tan u=u$ in $(\pi,3\pi/2)$ and equals $1/\sqrt{1+u^2}$. This root exceeds $4.4$ since $\tan(4.4)<1/(3\pi/2-4.4)<4.4$. For all $u\ne0$ we also have $|s(u)|\le1/|u|$.

For $t\ge b$ write $L_0=\sqrt{3M}\,t$, $R_0=\max(4.5,L_0)$, and
\[
 a_i=c_i^2/M,\qquad \ell(a)=\min\{aL_0^2/6,1+a(\log R_0-1)\}.
\]
Then $|s(u_i)|\le e^{-\ell(a_i)}$. Indeed for $|u_i|\le\pi$ use the central Gaussian bound from the sine product. Beyond $\pi$ use the side lobe estimate and the decrease of $(\log r-1)/r^2$ for $r\ge4.5$, comparing first to $4.5$ when $|u_i|<4.5<L_0$. Here $\ell(0)=0$ and $\ell(1)=\log R_0$. Since $\sum a_i=9/2$, concavity implies
\[
 \sum_i\ell(a_i)\ge4\ell(1)+\ell(1/2)
\]
by moving pairs of interior coordinates to endpoints at fixed sum. If $m\le M/2$ the same argument gives $9\ell(1/2)$ instead. Thus
\begin{equation}\label{eq:slab6}
 \begin{gathered}
 |\Phi|\le P_L(t),\qquad |E|\le .078 t^2\min(R_0,5)P_L(t),\\
 \begin{aligned}
 P_M&=R_0^{-4}\max(e^{-Mt^2/4},.287),\\
 P_{M/2}&=\max(\gamma,.006R_0^{-4}).
 \end{aligned}
 \end{gathered}
\end{equation}
Indeed $(4.5e)^{-1/2}<.287$ and $e^{-9/2}/\sqrt{4.5}<.006$. Omitting factor $i$ costs at most $\exp\ell(a_i)\le R_0$ in the product bound, and $\sum .026u_i^2=.078t^2$. If $R_0=L_0>5$, the alternative factor 5 follows from
\[
 \min(1,25/(aL_0^2))e^{1+a(\log L_0-1)}\le5\quad(0<a\le1).
\]
The left side first increases up to $25/L_0^2$, then has convex logarithm. The values at this break and at one are at most five by the same decrease of $(\log r-1)/r^2$ and by $25/L_0\le5$.

\subsection{Finite integral bounds}

Here are full details of a rational interval check for \eqref{eq:slab3}. Decimal endpoints are exact rationals. All extra rounding of scalar enclosures, integrals per cell and final bounds is outwards on the $10^{-10}$ grid. To enclose $e^x$ for $0\le x\le55$ sum through degree 37 at $y=x/8$, add $y^{38}/(38!(1-y/39))$ for the upper remainder, and take eighth powers. Round both bounds outwards before taking reciprocals for $e^{-x}$ and again afterwards, or use $[0,10^{-10}]$ for $x>40$. Use $3.1415<\pi<3.1416$. For example $(.39894)^2\cdot 2\cdot3.1416<1$.

On the frequency interval $[.01,10]$ use cells $[l,r]$ of width $.01$. Up to $b$ use \eqref{eq:slab4} at $r$. In \eqref{eq:slab5} split $[0,L]$ for $\delta$ into 12 equal intervals $[\delta_-,\delta_+]$. Enclose the middle quantity in \eqref{eq:slab5} between
\[
 (1+\delta_- l^2/3)e^{-(K_0(r)\delta_+-\delta_-^2)r^4/20}
 \quad\text{and}\quad B(Lr^2)e^{-(\delta_--L^2)_+ l^4/20},
\]
where $K_0(r)$ means its value at frequency $r$. Subtract one and multiply both signed error magnitudes by $(6/175)\delta_+r^4$, maximizing separately over the 12 intervals. Apply $\gamma(l)$ to the resulting bounds for $Q/\gamma$ and the bounds for $P/\gamma$. Beyond $b$ use \eqref{eq:slab6} and triangle inequalities with the Gaussian comparison terms, where $|1-\delta t^4/20|\le1+Lr^4/20$. Use the left endpoint for decaying factors and $\max(4.5,.8164 l)$ in place of $R_0$, with positive powers of $t$ taken at $r$. This is valid also for the product $\min(R_0,5)P_{M/2}$ since $\gamma$ can dominate only while $R_0=4.5$, and $\min(R_0,5)R_0^{-4}$ decreases.

On $0\le t\le.01$ use $|P|\le.012t^4$, $|Q|\le.008t^4$ by \eqref{eq:slab4}, \eqref{eq:slab5}, $K_0-1\le.05t^2$ and $V\le.012 t^4$. Thus $10^{-10}$ bounds the integrated cost for each calculation below using $|K(y)|\le3y$ and $|\sin y|\le\min(y,1)$, including after division by $z$ in the short slab calculation. For $t\ge10$ and $.55\le z\le2.45$, the explicit formula gives $|K(zt)|\le4+.98t\le1.4t$. Hence the tail costs for \eqref{eq:slab3} and the mass error are bounded by
\[
 \frac{2\cdot.287}{3.1415\cdot.8164^4}
 \left(\frac{1.4}{3\cdot10^3}+\frac{.39}{2\cdot10^2}\right)+10^{-10}.
\]
The last allowance covers the Gaussian terms by integration by parts at 10.

For the Gaussian quantities at positive $z$ use $1/d$ through term $j=28$ plus an upper tail of the next term divided by $1-v/61$. Use $w=v/(1/d-1)$, and lower bound $p_0=2z\varphi(z)/d$ using $\varphi(0)>.39894$ and the unrounded partial sum for $1/d$. For $x=p_0^2/(1-d)$ take the lower bound computed this way, checked to exceed one, and use $\log x\ge2(y+y^3/3)$ with $y=(x-1)/(x+1)$ to bound $F$ from below.

\subsection{The two ranges of slab widths}

For $0<z\le.55$ take $L=M/2$, possible by $m\le z^2/3$. The Gaussian bounds at $.55$ give $w\ge2.75$, $p_0/z>.75$ and $F>.043$ throughout by monotonicity. Here $p_0/z$ decreases by monotonicity of the normal density. In $S$ substitute $d\le1$, $w\ge2.75$ and minimize the resulting concave quadratic at $0,.55^2$. This gives $dS/20\ge-.21$. Charge
\[
 \frac2\pi\int_0^\infty(3|P|+|Q|)\,dt
\]
as the error in \eqref{eq:slab3} divided by $z$. Use the preceding cells and for $t\ge10$ use
\[
 \frac{2\cdot .006}{3.1415\cdot.8164^4}(10^{-3}+.39/10)+10^{-10}
\]
from \eqref{eq:slab6}. The total upper bound is $.0058160172<.03$. This also bounds the mass error $|p-p_0(1+\delta d(v-3)/20)|/z$ by the interval multiplier. Thus $p\ge.94p_0$ since $.55^2/20+.03/.75<.06$. Substituting into \eqref{eq:slab3} with the full endpoint enclosure for $F(.55)$ yields
\[
 pG/z\ge .75\left(.94F(.55)-.21(.55)^2/3\right)-.0058160172\ge.0107546453.
\]

For $.55\le z\le2.45$ take $L=M$. The bound for $(2/\pi)\int_0^\infty |P|\,dt/t$ is $.0029992323<.01$ by the same cells, using $1/l$ for the reciprocal on each cell. Hence again $p\ge.94p_0$ since $p_0>.4$ and $3M/20+.01/.4<.06$.

Split this range into 76 cells $[a,a']$ of width $1/40$. Use the Gaussian bounds at their endpoints for ranges of $d$ and $w$. Lower bound $S$ by using the lower or upper endpoint of each coefficient range according to sign. On each side of $v=1,3$ the resulting polynomial is concave, so use the minimum at the endpoints of each piece. Call this minimum capped above by zero $S_-$. Bound the first two terms in \eqref{eq:slab3} from below by
\[
 p_0(a)\left(.94F(a')+\min(M,(a')^2/3)d_{\max} S_-/20\right)
\]
using the lower bounds just given for $p_0,F$ and checking the parenthesis is positive.

On a frequency cell take $y\in[al,a'r]$. When $al<.5$ enclose $K$ by $\pm3a'r$ and sine by $[0,a'r]$. Otherwise evaluate sine and cosine at the midpoint rounded to the nearest hundredth with ties upward, using the Taylor polynomials of degrees 121 and 120. Their errors are at most $28^{121}/121!<10^{-10}$. Round the results down on the stated grid and allow $2\cdot10^{-10}$ plus the maximum distance from that rounded argument to the two endpoints, intersecting with $[-1,1]$. Use ordinary interval arithmetic in the two terms of $K$. For $P\in[-p_-,p_+]$ and $K\in[k_-,k_+]$ charge $\max(0,k_+ p_-,-k_-p_+)$, and likewise for $Q$ times sine. Multiply the sum of costs by $.02/(3.1415 l)$ and sum in frequency including both tails. In units of $10^{-10}$ the minimum lower bounds for $pG$ in consecutive groups of five cells (one in the last group) are
\[
 \begin{array}{rrrr}
 26628575&15277581&15777717&53955237\\
 94789485&132160758&164368836&188702117\\
 203985953&204559527&191974803&170682778\\
 141441199&107619658&71745779&64577076
 \end{array}
\]
Thus all lower bounds are positive, completing the proof. The last digits of the decimals in this subsection depend on the order of the outward roundings, and any valid order suffices.

\section{Small residual variance and separated coordinates}\label{sec:tails}

Assume throughout this section that the cut is active. Thus
$\sigma>0$ and $C>0$. We first work with the sum starting at the
third coordinate. For fixed remaining coordinates the second one runs over an interval
whose half-length is smaller than one by a truncated ramp in this sum.
The first three moments of the ramp control the variance after a shear. We then return to the cap estimate to handle large
separations, and finally use a triangle in the second and third
coordinates when the variance after both of them is small.

\subsection{An interval with a moving midpoint}

\begin{proposition}\label{prop:low}
Suppose the cut is active. If $u\ge5$, then $G(K)>0$.
\end{proposition}

By Proposition~\ref{prop:cap} we may assume
$A^2<2(B^2+3\sigma^2)$. Thus $d>13/4$, since otherwise $A/\sigma=u-d/2$ gives
$A^2/\sigma^2\ge(5-d/2)^2\ge6+d^2/2$. Put $h=\min(s,7/4)$. In particular $d\ge5-h$.
We keep the actual separation $s$ in all random variables.

Let $X_i$ be independent uniforms on $[-1,1]$ and put
\[
 c_i=|a_{i+2}|/\sigma,\quad S=\sum_i c_iX_i,\quad Y=|S|,\quad
 W=\sum_i (3X_i^2-1),\qquad \E Y^2=1 .
\]
Write $f$ for the density of $Y$ on the positive axis, extended to zero
by the right limit. It is nonincreasing and log-concave. By
Section~\ref{sec:setup}, $f(0)\le\sqrt{2/3}<.817$ and
$\sqrt{2/\pi}\le\E Y\le\sqrt3/2<.867$. Also
\begin{equation}\label{eq:tails-ball}
 \Prb(Y\le y)\ge y/\sqrt3\qquad(0\le y\le 1.15).
\end{equation}
Indeed $Y$ is conditionally uniform on $[0,R]$ with $\E R^2=3$.
The tangent to $y/\sqrt v$ at $v=3$ lies below
$\min(1,y/\sqrt v)$ on $v>0$ when $y\le2/\sqrt3$.
By multiplying $\sinh v/v\le e^{v^2/6}$ from the series, then using
exponential Markov, $\Prb(Y>y)\le2e^{-y^2/2}$ for $y\ge0$.
Consequently $Y'=\min(Y,u)$ satisfies
\[
 \E Y'>.7978,\qquad \E[(Y')^2]>.99998
\]
since the losses are bounded by $2e^{-u^2/2}/u$ and $4e^{-u^2/2}$.

\paragraph{Moments of the excess.}
Write
\[
 L=\min((Y-s)_+,d),\quad \mu=\E L>0,\quad q=\Prb(Y>s),\quad
 b=\mu/q,\quad r=\E L^2/\mu,\quad x=s+r.
\]
We will use
\begin{equation}\label{eq:tails-mom}
 \mu\le r\le1.26,\quad \mu x^2\le r,\quad r\le2b,\quad
 \E L^3/\mu\ge9r^2/8 .
\end{equation}
Cauchy gives $\mu\le r$ and $\mu x^2\le r$ using $\E[LY']=\mu x$.
Also $r/2$ is the mean under the density proportional to
$\Prb(Y>s+y)$ on $0<y<d$. Its ratio to the density proportional to
$\Prb(Y>y)$ on $y>0$ is nonincreasing by log concavity of survival.
Thus $r\le \E Y^2/\E Y<1.26$. The same log concavity gives
$\int_v^d\Prb(L>y)\,dy\le b\Prb(L>v)$ for $0\le v<d$ by comparing
the survival ratio at $v$ to the one at zero. Integrating gives
$r\le2b$.

Separate the mass $a_0=\Prb(Y\ge u)$ of $L$ at $d$. The remaining
density on $(0,d)$ is nonincreasing, hence a mixture of uniforms
starting at zero. Cauchy on the first and third moments of their
lengths, enlarging the first moment denominator, gives
\[
 \E L^3\ge a_0 d^3+\tfrac98(\mu r-a_0 d^2)^2/\mu\ge\tfrac98\mu r^2,
\]
where $d\ge9r/4$.

Define $m$ as the maximum of zero and
\begin{equation}\label{eq:tails-m}
 .7978-h,\qquad (.7978-h/2)\frac r{r+h},\qquad
 \frac{.99998-h^2/3}{2h+r+4h^2/(3r)},
\end{equation}
including $.7978-h+.2886h^2$ for $h\le1.15$. Then $\mu\ge m$.
For $h=7/4$ we simply have $m=0$. Otherwise $h=s$ and
$Y_0=\min(Y,s)$ has mean at most $s(1+q)/2$ and second moment
at most $s^2(1+2q)/3$ by monotonicity of $f$. Use
$\E Y'=\E Y_0+\mu$, $\E[(Y')^2]=\E Y_0^2+(2s+r)\mu$ and $q\le2\mu/r$.
The optional term uses $\E(s-Y)_+\ge s^2/(2\sqrt3)$
from \eqref{eq:tails-ball}.

\paragraph{Trace.}
Let $Q(v)=4\E[W(S-v)_+]$, $T(v)=\E[S\one_{\{S>v\}}]$.
For $v\ge0$ in the open support of $S$, integration by parts gives
\[
 \begin{aligned}
 Q(v)&=\tfrac12 f(v)\E\Big[\sum_i c_i^2(1-X_i^2)^2\mid S=v\Big],\\
 2T(v)&=\tfrac12 f(v)\E\Big[\sum_i c_i^2(1-X_i^2)\mid S=v\Big].
 \end{aligned}
\]
Use $((1-x^2)^2)''=4(3x^2-1)$ and $(1-x^2)'=-2x$, integrating
in the indicated coordinate up to the cutoff. The weighted densities
are continuous there since the weights vanish at the endpoints.
Thus
\[
 \frac{8T(v)^2}{3f(v)}\le Q(v)\le2T(v)\le\tfrac32f(v).
\]
Set $w=\E[Y\mid Y>s]\ge\E Y$, $\lambda=f(s)/q$ and $M=d(u+s)/3$.
We have $T'(v)=-v f(v)/2\le-2vT(v)/3$. Log concavity of survival
gives $\Prb(Y>u)\le q e^{-\lambda d}$ and the conditional mean
excess at $u$ is at most the one at $s$, when defined. Hence
\begin{equation}\label{eq:tails-q}
 \frac{Q(u)}{Q(s)}
 \le\frac{3\lambda}{2w}\min\{e^{-M},(1+d/w)e^{-\lambda d}\}
 \le\frac3{2w}\left(\frac{u+s}3+\frac1w\right)e^{-M}<.005 .
\end{equation}
The middle step maximizes at $\lambda d=M+\log(1+d/w)>1$.
For the last use $w>.7978$ and put $v=u+s$. If $v\le6.75$,
$M\ge v(10-v)/3\ge7.3125$ on $[5,6.75]$. Otherwise $M\ge13v/12$
and the resulting bound decreases. For $u$ outside the open support
the numerator vanishes.

By symmetry $R_0=\E[WL]/\mu=(Q(s)-Q(u))/(2\mu)$. Since
$2T(s)\ge sq+\mu$ and $b\le1/\lambda$ by log concavity of survival,
\[
 R_0\ge .995(s+b)^2/(3z),\qquad z=b^2f(s)/\mu\le1.
\]
Also $z\le.817 b^2/\mu$ and $z\le b(b-\mu)/(s\mu)$ at $s>0$
since $s f(s)\le1-q$. Dividing $(s+b)^2$ by either bound gives
a nonincreasing ratio in $b$ up to the root where that bound reaches
one. Beyond the root use $z\le1$. With \eqref{eq:tails-mom} and
$m\le\mu$, this gives
\begin{equation}\label{eq:tails-trace-a}
 R_0\ge .995(h+b_*)^2/3,\qquad
 b_*=\max\left\{r/2,\sqrt{m/.817},(m+\sqrt{m^2+4mh})/2\right\}.
\end{equation}
At $s=0$ the last root is $m\le b$.

For $s\le.6$ there is a second estimate. On the zero slice each
marginal has an even density nonincreasing on the positive axis, or is
a point mass at zero. Thus $Q(0)\ge(8/5)T(0)$ by comparing the
integrals of $(1-x^2)^2$ and $1-x^2$ with their uniform ratio $4/5$
using positive correlation under the weight $1-x^2$. Also
\[
 Q'(v)=-2f(v)\E\Big[\sum_i c_i X_i(1-X_i^2)\mid S=v\Big]\ge -2vf(v).
\]
This follows by the first integration by parts and
$\E[X_i^3\mid S=v]\ge0$ at $v\ge0$, comparing the deleted density
at $v-c_i x$ and $v+c_i x$ for $x>0$, or directly for a single term.
Thus $Q(s)/2\ge.4\E Y-.409s^2$. Since
$\mu\le\E Y-s+.409s^2$ by the density bound, \eqref{eq:tails-q} yields
\begin{equation}\label{eq:tails-trace-b}
 R_0\ge.995\left(.4+\frac{.4s-.573s^2}{\min(r,.867-s+.409s^2)}\right).
\end{equation}
Let $R_*$ be the maximum of the applicable lower bounds
\eqref{eq:tails-trace-a} and \eqref{eq:tails-trace-b},
capped above at $\max(1,(h+r)^2/3)$.

\paragraph{The shear and the residual direction.}
Set $\theta=1/d$, $e=\theta L$, $p=1-\theta\mu$ and $v=r^2/8$.
After eliminating the first coordinate, the interval in the second
has half-length $1-e$ and midpoint $-e\operatorname{sgn}S$
where nonempty. Add $\theta kS$ to this coordinate by a shear.
Its variance multiplied by three in the retained cube is $J/p$, where
\[
 J=\E(1-e)^3+3\theta^2\E[(1-e)(L-kY')^2].
\]
Here $Y'=Y$ when $e<1$. We have
\[
 \E(L-kY')^2\le\mu r-2k\mu x+k^2,\qquad
 \E[L(L-kY')^2]\ge\mu(r-kx)^2
\]
by Jensen under the density $L/\mu$ for the second bound.
Using \eqref{eq:tails-mom} and minimizing the quadratic at
$k=\mu x(1-\theta r)/(1-\theta\mu x^2)$ gives
\begin{align*}
 \frac{J-p^3}{\theta^2\mu}
 &\le 6r-3\mu-\theta(4r^2+v-\mu^2)
      -\frac{3\mu x^2(1-\theta r)^2}{1-\theta\mu x^2}\\
 &=6r-3\mu(1+x^2)
   -\theta\left[v+r^2-\mu^2+\frac{3(r-\mu x^2)^2}{1-\theta\mu x^2}\right]
   =:C_0 .
\end{align*}
The denominator is positive by $\theta\mu x^2\le\theta r<.388$.

The scaled variance along the residual direction of $S$ is
$q_*=\E[Y^2(1-e)]/p\le1$ by monotonicity. Since
$\E[LY^2]\ge\E[L(s+L)^2]\ge\mu(x^2+v)$, we have
$1-q_*\ge\theta\mu H/p$ with $H=(x^2+v-1)_+$.
The residual trace deficit is $\theta\mu R_0/p$.
Hadamard with the two indicated directions and the trace estimate on
the others gives
\[
 G(K)\ge \theta\mu R_*/p+q_*-1-\log q_*-\log(J/p^3).
\]
Use $q_*-1-\log q_*\ge(1-q_*)^2/2$. Exponentiate the gains, using the
constant and linear terms and the square term for the trace, and
compare with $J/p^3$. A sufficient test for strictness is
\begin{equation}\label{eq:tails-test}
 F:=\frac{p^2}{\theta} R_*+\frac{\mu p}2(H^2+R_*^2)-C_0>0 .
\end{equation}

For fixed $s,r,R_*$ this $F$ increases in $\mu$ on $0\le\mu\le r$,
$\mu x^2\le r$. Indeed
\[
 -\partial_\mu C_0=3-2\theta\mu+
 \frac{3x^2(1-\theta r)^2}{(1-\theta\mu x^2)^2}>2R_*,
\]
using $\theta r<.388$ and $R_*\le\max(1,x^2/3)$. The middle term
increases and the first has derivative $-2pR_*$. Hence put $\mu=m$.
For $s\ge7/4$ we now have $\mu=0$, so the expression no longer
depends on $x$. We may take $x=h+r$ in every case.

For $0<\theta\le1/(5-h)$ we have
\[
 \partial_\theta F\le-(\theta^{-2}-\mu^2)R_*+\tfrac{33}8r^2-\mu^2
\]
by $(r-\mu x^2)/(1-\theta\mu x^2)\le r$. This is negative if $R_*\ge1$
since $\theta r<.388$. Otherwise $(5-h)^2 R_*>(33/8)r^2$ suffices.
Up to $h=.6$ use $4.4^2(.398)>(33/8)1.26^2$.
For $.6\le h\le7/4$ use
\[
 (5-h)^2 R_*/r^2\ge(.995/3)(5-h)^2(h/1.26+1/2)^2>33/8
\]
by checking the positive concave quadratic before squaring at both ends.
Thus in \eqref{eq:tails-test} take $\theta=1/(5-h)$.

\paragraph{Rational verification.}
Start with the rectangle $[l,h_1]\times[j,k]=[0,7/4]\times[0,1.26]$
for $h,r$. Form $m_0$ from the maximum defining $m$ by replacing
$h$ with $h_1$ and $r$ with $j$, except that the lone $r$ in
$2h+r+4h^2/(3r)$ is replaced by $k$. Omit both $r$-dependent bounds
if $j=0$ and include the optional quadratic only for $h_1\le1.15$.
Then $m_0\le m$ by monotonicity, since negative numerators cannot
affect the maximum. Discard if $m_0>k$ or $m_0(l+j)^2>k$.
Otherwise use $\mu=m_0$ by the same monotonicity in \eqref{eq:tails-test}.

For a lower bound $T_0$ on $R_*$ substitute $l,j,m_0$ in
\eqref{eq:tails-trace-a} and the cap, rounding the two square roots
down to multiples of $10^{-6}$ by integer square root.
Include \eqref{eq:tails-trace-b} before the cap only if $h_1\le.6$,
using the smaller endpoint numerator by concavity and denominator
$\min(k,.867-l+.409l^2)$ by monotonicity. Set
\[
 X_0=(l+j)^2,\quad V=j^2/8,\quad P=1-m_0/(5-h_1),\quad
 D=(j-m_0(h_1+k)^2)_+.
\]
A lower bound on $F$ is
\begin{align*}
 &(5-h_1)P^2 T_0+\frac{m_0P}2[(X_0+V-1)_+^2+T_0^2]-6k+3m_0(1+X_0)\\
 &\hspace{20mm}+\frac{V+(j^2-m_0^2)_++3D^2/(1-m_0X_0/(5-l))}{5-l}.
\end{align*}
This follows term by term using $\mu,\mu x^2\le r$.
Accept a positive bound, otherwise bisect the longer side, choosing
$r$ on ties. Use exact arithmetic throughout and fail if unresolved
after 26 bisections along any path. This succeeds with $4629$ terminal
rectangles including those discarded. This proves Proposition~\ref{prop:low}.

\subsection{The variance term in the cap estimate}

\begin{proposition}\label{prop:overlap}
Suppose the cut is active. If $s\ge25/14$ and $d^2\ge24/7$, then $G(K)>0$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:low} take $u<5$.
Use the notation of Lemma~\ref{lem:cap} with the coefficients after
$A$ rescaled so that $|b|^2=3$. Write
\[
 a=\max_i b_i=\frac{d/2}{\sqrt{1+d^2/12}},\qquad
 z=\frac{\sqrt3 A}{\sqrt{B^2+3\sigma^2}}
 \ge Z_0(a):=a+\frac{25}{14}\sqrt{1-a^2/3}.
\]
Take $z<\sqrt6<2.45$ by Proposition~\ref{prop:cap}.
We have $\sqrt{2/3}\le a<1.18$ by
$\sqrt{24/7}\le d\le5-25/14$. On $[1,1.18]$ the concave function
$Z_0$ exceeds $2.45$ at both ends. Thus $a<1$ and there are at
least four nonzero coefficients after $A$. On $[\sqrt{2/3},1]$ put
$x=(a-.817)_+$. Comparing $Z_0$ with the convex lower bound at
both endpoints gives $z\ge2.391+.35x$.

We retain the remainder in Cauchy's inequality in \eqref{eq:cap-id}.
For $v=z-b_iX_i$ we have $v\ge z-a\ge a$, so the first line of
\eqref{eq:cap-id} for the deleted sum, using $w_j\le1$, gives
\[
 H_i=-f_i'(v)\ge\frac{2v}{3-b_i^2} f_i(v)\ge1.34 f_i(v)
 \quad\text{almost surely}.
\]
Both sides vanish outside the support. The last step follows by
completing the square since $2(2.391)-3(1.34)>1/1.34$.

On the slice $Z=z$ choose an index $i$ independently with probabilities
$b_i^2/3$ and let $w=1-X_i^2$ under this joint law, with mean $\mu$.
For $q=\Prb(Z>z)>0$ and $\lambda=2zf(z)/(3(-f'(z)))$,
\begin{align*}
 \E[W\one_{\{Z>z\}}]-\frac{z^2 f(z)^2}{3(-f'(z))}
 &=\tfrac14\sum_i b_i^2\E[H_i(w_i-\lambda)^2]\\
 &\ge\tfrac34(1.34) f(z)\Var w .
\end{align*}
Here we used the conditional density $f_i(z-b_i y)/(2f(z))$ on
$[-1,1]$ and minimized over constants. A single integration by parts
gives $3 f(z)\mu=2\E[Z\one_{\{Z>z\}}]\ge2zq$. Therefore
\begin{equation}\label{eq:tails-gain}
 \E[W\one_{\{Z>z\}}]/q\ge z^2/3+(1.34 z/2)(\Var w)/\mu .
\end{equation}

Each conditional density just displayed is nondecreasing, hence is a
mixture of uniforms on $[1-r,1]$. For such a uniform $V$, set
$m=\E(1-V^2)=r-r^2/3$ and $v=2-r$. We have
$\tfrac23(1-\E V)\le m\le\tfrac34$, and direct integration gives
\[
 \E[(1-V^2)^2]-\tfrac43m^2+\tfrac3{10}m^3
 =\frac{r^3}{270}(1-5v+9v^2+3v^3)\ge0.
\]
The function $4m^2/3-3m^3/10$ is convex on $[0,3/4]$.
Average over the mixture and the index, using
$\E[X_i\mid Z=z]\ge0$ and $\sum b_i\E[X_i\mid Z=z]=z$. This yields
\[
 \tfrac23(1-az/3)\le\mu\le\tfrac34,\qquad
 (\Var w)/\mu\ge\psi(\mu),\qquad \psi(v)=v(1/3-.3v).
\]
Since $z<2.45$, $\mu\ge m_0:=.2218-.545x>0$.
By concavity and $\psi(.75)>\psi(.2218)\ge\psi(m_0)$ we have
$\psi(\mu)\ge\psi(m_0)$. Using $\psi'\le1/3$ and $1.34z/2>1.6$,
the right side of \eqref{eq:tails-gain} is bounded below by
\[
 \frac{(2.391)^2}{3}+1.6\psi(.2218)
   +\left(\frac{2(2.391)(.35)}3-\frac{1.6(.545)}3\right)x>2.
\]
The trace argument of Proposition~\ref{prop:cap} concludes the proof.
\end{proof}

\subsection{Two triangles in a square}

\begin{proposition}\label{prop:triangle}
Suppose the cut is active and define $t\ge0$ by $t^2=\sum_{i\ge4}a_i^2/(3C^2)$. Then $G(K)>0$ if
$t\le1/3$, or if $A\ge B+C$ and $t\le1/2$.
\end{proposition}

\paragraph{Geometry.}
Use $b=C/B\le1$, $h=(B+C-A)/C\le1$. After eliminating $A$ the
excluded event in independent uniform coordinates on $[-1,1]$ is
\[
 E=\{|X/b+Y+Z|>1/b+1-h\},\qquad Z=\sum_{i\ge4}d_iU_i,\quad d_i=|a_i|/C .
\]
Here $\E Z^2=t^2$. Put $r=(h+Z)_+$, $M_j=\E r^j$,
$P=\Prb(E)>0$, $p=1-P$ and
\[
 W_2=3X^2+3Y^2-2,\quad W_U=\sum_i(3U_i^2-1),\quad
 Q=2+3t^2,\qquad H=3(X+Y+Z)^2/Q-1 .
\]
The positive cap at fixed $Z$ is the triangle
$x=(1-X)/b\ge0$, $y=1-Y\ge0$, $x+y<r$, clipped at $x=2/b$ and $y=2$.
After integration the reflected cap doubles the contribution.
Thus the full triangle has weight $br^2/4$ in expectation.
The averages on it of $W_2-2$ and $H$, respectively, are
\begin{equation}\label{eq:tails-triangle}
 \begin{aligned}
 &2-2(1+b)r+(1+b^2)r^2/2,\\
 &\frac{3(2-h)^2}{Q}-1+\frac{2(2-h)(2-b)}Q r
   +\frac{3-3b+b^2}{2Q}r^2.
 \end{aligned}
\end{equation}
Indeed $X+Y+Z=2-h+(1-b)x+(r-x-y)$ there.
The three variables $x,y,r-x-y$ have means $r/3$, second moments
$r^2/6$ and pairwise mixed moments $r^2/12$.

Write $J(v)=\E[W_U(Z-v)_+^2]$. Inclusion-exclusion and two integrations
by parts using $((1-x^2)^2)''=4(3x^2-1)$ give
\begin{equation}\label{eq:tails-j}
 \begin{aligned}
 \E[W_U\one_E]&=\frac b4[J(-h)-J(2-h)-J(2/b-h)+J(2+2/b-h)],\\
 J(v)&=\tfrac12\sum_i d_i^2 \E[(1-U_i^2)^2\one_{\{Z>v\}}].
 \end{aligned}
\end{equation}
Set $T=\E[(W_2-2+W_U)\one_E]$, $D=\E[H\one_E]$.
For $0<p_*\le1$, $g\ge0$ and $A_*\ge g-\log(p_*^2(1+g))$, we have
$A_*\ge0$ and the tangent in \eqref{eq:tan} gives
\begin{equation}\label{eq:tails-tangent}
 pG(K)\ge T+2(1-p_*)-A_* p+gD .
\end{equation}
Here we use the unit direction of $X+Y+Z$ with gain $g$.
In particular $T\ge0$ suffices, since taking $p_*=p,g=0$ and the exact
logarithm gives the extra term $2(P+p\log p)>0$.

\paragraph{Shallow caps.}
For $.6\le z\le.8$ we have
\begin{equation}\label{eq:tails-shallow}
 \frac4b\E[(W_2-2)\one_E]\ge(2-z^2)M_2-(4-2z)M_3 .
\end{equation}
Up to $r=2$ the first line of \eqref{eq:tails-triangle} is minimized
at $b=1$. Take the tangent of $2-4r+r^2$ at $z$. Beyond two the
tangent is at most $-2-(2-z)^2\le-3.44$, while the clipped mean
is at least $-2.5$. Indeed on each coordinate line a uniform variable
on $[v,1]$ has mean of three times its square minus one equal to
$v+v^2\ge-1/4$. Thus the negative tangent may still be multiplied
by the full triangular area.

First take $h\le0$, $t\le1/2$, so $t>0$. We claim
\begin{equation}\label{eq:tails-integrated}
 J(v)\ge\tfrac23\E[(Z-v)_+^2]\qquad(v\ge0).
\end{equation}
For $q=\Prb(Z>v)>0$, let $x,y$ be the conditional first and second
moments of $Z-v$ on this event. Log concavity of survival gives
$y\le2x^2$ by the decreasing mean excess argument of
\eqref{eq:tails-mom}. The conditional density is bounded by $f_Z(v)/q$,
so integrating the lower survival bound $(1-u f_Z(v)/q)_+$ over
$u\ge0$ gives $x\ge q/(2f_Z(v))$. The mass on $[-v,v]$ is at least
$2vf_Z(v)$, hence $2q\le1/(1+v/(2x))$. The conditional second
moment on the middle interval is at most $v^2/3$ when it has mass.
It follows that
\[
 t^2\le v^2/3+\frac{2v^2/3+2vx+y}{1+v/(2x)}
 \le y+2vx+v^2/2\le (y+vx)^2/y .
\]
Integration by parts gives
$\sum_i d_i^2\E[(1-U_i^2)\one_{\{Z>v\}}]=2\E[Z(Z-v)_+]=2q(y+vx)$.
Apply Cauchy to \eqref{eq:tails-j} to obtain
$J(v)\ge 2q(y+vx)^2/(3t^2)$. This proves \eqref{eq:tails-integrated},
which also holds at $q=0$.

Under the normalized weight $(1-U_i^2)^2$ the projection has a
symmetric log-concave law. Its tail at $v+2$ is at most its tail at
$v$ times twice its tail at 2, for $v\ge0$. The latter tail at 2
is at most the unweighted $\Prb(Z>2)$. Indeed given $|U_i|$ the
conditional probability of a symmetric central interval decreases
with $|U_i|$ by unimodality of the other sum. The same holds for
a deterministic zero remainder. By \eqref{eq:tails-j} and the
exponential bound on this one-sided tail,
\[
 \frac4b\E[W_U\one_E]\ge(1-4e^{-2/t^2})J(-h)>.66 M_2 .
\]
The ratio $M_3/M_2$ increases with $h$ on the active range because
the densities proportional to $r^2 f_Z(r-h)$ for $r>0$ are ordered
by monotone likelihood ratio by log concavity, including the ordered
supports. Its value at zero is
$\E|Z|^3/t^2\le\sqrt{8/\pi}\,t<.8$ by Section~\ref{sec:setup}.
Use \eqref{eq:tails-shallow} at $z=.8$ to get
$4T/b>(.66-.56)M_2>0$.

Now take $0<h\le1$, $t\le1/3$. By the same monotonicity in $|U_i|$,
\begin{equation}\label{eq:tails-side}
 J(-h)\ge .8t^2\Prb(Z>-h),\qquad
 J(2/b-h)\le J(2-h)\le1.5t^2\Prb(Z>2-h).
\end{equation}
Indeed the weight in \eqref{eq:tails-j} has mean $8/15$ and decreases
a positive tail under normalization.

Put $\rho=t^2/h^2$. Expanding the ordinary moments of $Z+h$ yields
\begin{equation}\label{eq:tails-raw}
 \frac{M_2}{h^2}\ge1+\rho-\frac{3\rho^2}{32},\qquad
 h(1+3\rho)\le\frac{M_3}{h^2}\le h(1+3\rho+81\rho^2/512).
\end{equation}
For the corrections use
$\E[(Z-h)_+^k]\le(3/2)t^4\max_{v>h}(v-h)^k/v^4$
by symmetry and the fourth moment bound. The maxima occur at $2h$
and $4h$ for $k=2,3$ respectively.

If $h\le.6t$, then $M_2\le1.36 t^2$. Use \eqref{eq:tails-raw} at
$.6t$ and monotonicity in $h$ to get $M_3/M_2\le2.074t<.692$.
By \eqref{eq:tails-side}, since $2-h\ge1.8$,
$4\E[W_U\one_E]/b\ge.399t^2$. Now \eqref{eq:tails-shallow} at
$z=.692$ suffices since $.399/1.36+2-4(.692)+.692^2>0$.

\paragraph{All other depths.}
We have $0<h\le1$, $0\le\rho\le25/9$, $9h^2\rho\le1$.
By Proposition~\ref{prop:low} take
$2/b+1-h<5\sqrt{1/3+t^2}\le10/3$, so $3/5\le b\le1$.
Use constants $k_0,k_4$ from the following table. The last two
columns report the verification below.
\[
 \begin{array}{c|cc|rr}
 \rho & k_0 & k_4 & \text{terminal boxes}&\text{maximum depth}\\ \hline
 {[0,1/4]}    &.68&1.6&66 &13\\
 {[1/4,3/4]}  &.62&1.6&26 &9\\
 {[3/4,25/9]} &.49&.9&177&14
 \end{array}
\]
Define
\[
 \begin{aligned}
 m_2&=1+\rho-3\rho^2/32,&m_3&=h(1+3\rho),\\
 m_3^+&=m_3+81h\rho^2/512,&m_4&=h^2(1+6\rho+k_4\rho^2).
 \end{aligned}
\]
Then $M_4/h^2\ge m_4$. Indeed $\E Z^4\ge(9/5)t^4$ by expanding the
independent moments and $\E Z^6\le15t^6$ by comparison of coefficients
in the product of the $\sinh v/v$ series with the Gaussian series.
The loss from $Z<-h$ costs at most half the fourth moment by symmetry.
In the first two bands use instead
\[
 \E[(Z-h)_+^4]\le \tfrac{15}2 t^6\max_{v>h}(v-h)^4/v^6
 = (120/729)\rho t^4\le.2 t^4 .
\]

With $\tau=bh^2/4$ we claim
\begin{equation}\label{eq:tails-controls}
 \begin{aligned}
 P&\ge\tau m,& m&=m_2-.002\rho,\\
 T&\ge\tau F,& F&=2m_2-2(1+b)m_3^++(1+b^2)m_4/2+k_0\rho,\\
 D&\ge\tau I/Q,& I&=(3(2-h)^2-Q)m_2+2(2-h)(2-b)m_3\\
 &&&\quad +(3-3b+b^2)m_4/2-.01\rho Q .
 \end{aligned}
\end{equation}
The full triangle contributions follow from \eqref{eq:tails-triangle}
and the moment bounds, since $3(2-h)^2-Q\ge3-7/3>0$.
We justify the clipping corrections and the coefficient $k_0$.

Set $e=(r-2)_+$. The area lost is bounded by the sum of the two
cut triangles, corresponding to replacing $r^2$ by $2e^2$.
On the removed part $|X|,|Y|\le1+e$ and $0\le X+Y+Z\le2+e$,
since $x\ge2/b$ or $y\ge2$ implies $bx+y\ge2$.
Thus $W_2-2\le2+12e+6e^2$ and $H\le5+6e+1.5e^2$.
At $t>0$ the exponential moment bound gives
$\E e^j\le(jt^2/\mathrm e)^j\exp(-1/(2t^2))$
by bounding the positive power by an exponential of rate $1/t^2$
and using $2-h\ge1$. Hence, componentwise,
\[
 (\E e^2,\E e^3,\E e^4)\le t^2(.00068,.00019,.000074)
\]
by $t\le1/3$, also valid at $t=0$. In units of $b/4$ the losses for
mass, $W_2-2$ and $H$ are at most $.002t^2,.009t^2,.01t^2$ respectively.

By \eqref{eq:tails-side} the two subtracted $J$ terms cost at most
$3t^2\exp(-4.5)\le.034t^2$. For $J(-h)$ we have
$\Prb(Z>-h)\ge1-1.5\rho^2\ge.90625$ in the first band by the fourth
moment. In the other two use
$\Prb(Z>-h)\ge1/2+\min(1/3,h/(2\sqrt3 t))$
by \eqref{eq:tails-ball} applied to $|Z|/t$ with the tangent valid
through $2/\sqrt3$, and monotonicity thereafter. This gives at least
$5/6$ in the second band and $1/2+.3/\sqrt3$ in the last.
Subtracting $.034+.009$ from .8 times each probability bound gives
at least $k_0$ in each band. This proves \eqref{eq:tails-controls}.

\paragraph{Polynomial verification.}
By \eqref{eq:tails-tangent} and \eqref{eq:tails-controls} it suffices
either to prove $\tau QF\ge0$ or to prove strict positivity of the
linear combination of
\begin{equation}\label{eq:tails-four}
 Q,\qquad \tau QF,\qquad \tau Qm,\qquad \tau I
\end{equation}
with respective coefficients $2(1-p_*)-A_*,1,A_*,g$.
The four polynomials have degrees at most $(6,3,3)$ separately in
$(h,\rho,b)$, since $Q=2+3h^2\rho$. Each root box is $[0,1]$ times a
band times $[3/5,1]$. Discard a box if its lower $h$ and $\rho$
endpoints already give $9h^2\rho>1$.

Use rational arithmetic. On each root box compute the Bernstein
coefficients of \eqref{eq:tails-four} in unit box coordinates at the
stated degrees. For clarity, on any one axis of degree $n$ use the
basis $\binom ni y^i(1-y)^{n-i}$. From a polynomial $P(y)$ the
coefficient of index $i$ is the coefficient of $z^i$ in
$(1+z)^n P(z/(1+z))$ divided by $\binom ni$. In particular, by
Lagrange interpolation at the integer nodes $0,\ldots,n$, this equals
\[
 \frac{i!(n-i)!}{(n!)^2}\sum_{j=0}^n (-1)^{n-j}\binom nj P(j)
 [z^i]\!\prod_{\substack{0\le k\le n\\k\ne j}} ((1-k)z-k).
\]
Here $[z^i]$ extracts a coefficient. Extrapolate the same polynomial
to all nodes and apply the formula in each variable.

Accept if the second polynomial has nonnegative coefficients and the
ones with last $h$ index are positive. Nonnegativity alone gives
$T\ge0$ on the entire box, sufficient by the strict volume gain for
$P>0$. Otherwise at the midpoint of the box set $p_*$ to $1-\tau m$
clipped to $[1/2,1]$ and $l$ to $\tau I/(Qp_*)$ clipped to $[0,4/5]$.
Use $g=l/(1-l)$ and $A_*=g-L(p_*^2(1+g))$, where for $x>0$
and $z=(x-1)/(x+1)$
\[
 L(x)=2\sum_{j=0}^{10}\frac{z^{2j+1}}{2j+1}
 -\frac{2|z|^{23}}{23(1-z^2)}\le\log x .
\]
Accept if the indicated linear combination has all Bernstein
coefficients positive. Otherwise bisect a longest side, taking the
first in the listed order on ties. For a bisection, coefficient $i$
on the left half is the binomial average with parameters $(i,1/2)$
of the first $i+1$ coefficients on that axis. On the right half take
the binomial average with parameters $(n-i,1/2)$ from index $i$
through $n$. These follow by substituting $y/2$ and $(1+y)/2$
in the basis. Fail if a branch is unresolved after 30 bisections.
All three bands pass with the counts above, including discards.
This proves Proposition~\ref{prop:triangle}.

\section{The interval comparison}\label{sec:interval}

\begin{proposition}\label{prop:interval}
For an active cut use \eqref{eq:parameters}. Suppose
\[
 0\le s\le1.79,\qquad d\ge1.85,\qquad u=s+d\le5 .
\]
If $c\le.8$, or if both $c\le1.05$ and $s\le.8$, then $G>0$.
\end{proposition}

The first two coordinates, conditional on all others, give an interval with
a moving midpoint. We shear in the direction of the residual sum and
bound the determinant by keeping the variance in that direction and
the variance of the sheared coordinate. A common choice of shear and
tangent over a rectangle reduces the proof to four scalar inequalities.

\subsection{A trace bound}

Let $V$ and the coordinates of $U$ be independent uniform variables on $[-1,1]$. In the residual coordinates after $A$ and $B$ put
\[
 Z=\sum_{i\ge4}|a_i|U_{i-3}/\sigma,\qquad S=cV+Z,\qquad Y=|S|,\qquad
 t^2=\E Z^2=1-c^2/3.
\]
Thus $\E S^2=1$. Write $W_V=3V^2-1$, $W_U=3|U|^2-\dim U$, $W=W_V+W_U$ and $\ell(y)=(u-\max(y,s))_+$. By the ordering, $d\ge2c$. We prove, with the error term $\Delta$ specified below,
\begin{equation}\label{eq:int3}
 -\E[W\ell(Y)]\ \ge\ .4 \E[Y\one_{\{s<Y\le u\}}]-\Delta .
\end{equation}

For the comparison write $\ell(Y)=d-(Y-s)_++(Y-u)_+$ and split the main term on the right into
$.8 \E[cV\one_{\{s<S\le u\}}]+.8 \E[Z\one_{\{s<S\le u\}}]$ by symmetry.

For $V$, the difference from its part of the main term is
\[
 \frac{c}{20}\E\left[K_1'((s-Z)/c)-K_1'((u-Z)/c)\right],\qquad
 K_1(x)=x(1-x^2)_+^2.
\]
Indeed apply two integrations by parts on $V$ using $((1-x^2)^2)''=4(3x^2-1)$ and one for the main term using $(1-x^2)'=-2x$. The difference at threshold $s$, including reflection, is $c/4$ times the mean of $(1-x^2)(1/5-x^2)$ at $x=(s-Z)/c$ inside the interval, zero outside. This is the formula since $K_1'=5(1-x^2)(1/5-x^2)$ there.

Write $Z$ as a mixture of uniforms on $[-r,r]$ by symmetric unimodality. Conditional on $r$ the expectation of the bracket equals
\[
 \frac c{2r}\left[K_1((s+r)/c)-K_1((s-r)/c)+K_1((u-r)/c)\right],
\]
since $u+r>c$. The first term is nonnegative and the possible losses from the other two occur on disjoint regions $r<s$ and $r>u$. The maximum absolute value of $K_1$ is $16/(25\sqrt5)<.287$. By \eqref{eq:five} applied to $Z$, $\E(1/r)\le.8165/t$. Thus the first loss is at most $(c/20)(.118c/t)$.

For $U$, integration in $V$ expresses the difference from its part of the main term as
\[
 \frac1{2c}\big[H(s-c)-H(s+c)-H(u-c)+H(u+c)\big],\quad
 H(v)=\E[W_U(Z-v)_+^2]-.8\E[Z(Z-v)_+].
\]
For $v\ge0$ use \eqref{eq:traceerror}, with largest length at most $c$. Then $H$ is odd and
\[
 0\le -H(v)\le (c^2/10)v f_Z(v)
          \max\{1/3,(1-v^2/c^2)_+^2\}.
\]
Here $f_Z$ denotes the density. Thus we need charge only the two positive signs at nonnegative arguments. With $v=(s-c)_+$, $v f_Z(v)\le\min(.5,.409v/t)$ by monotonicity and Ball. At $u+c$ use $(u+c)f_Z(u+c)\le 3t^2/(2(u+c)^2)$ by integrating the second moment from zero to $u+c$ and reflecting. Consequently the total loss in \eqref{eq:int3} is bounded by
\[
 \frac c{20}\left[\frac{.118 c}t+
 \min(.5,.409v/t)\max\{1/3,(1-v^2/c^2)_+^2\}+
 \frac{t^2}{2(u+c)^2}\right].
\]
For the upper band $.52\le s\le1.79$ take $\Delta=.013$. If $c\le.8$ then $t>.886$ and the middle term is at most $1/6$ since $.409(c/t)\max|K_1|<1/6$. Also $u\ge2.37$ and $c/(2.37+c)^2$ increases up to $.8$. The resulting bound is at most
\[
 .04(.118\cdot.8/.886+1/6)+.8/(40\cdot3.17^2)<.013.
\]
For $.8<c\le1.05$ and $s\le.8$, the middle term vanishes and $t>.795$. Use $.0525(.118\cdot1.05/.795+.5/3.17^2)<.013$. This proves \eqref{eq:int3} on the upper band.

For the lower band $0\le s\le.52$, let $s_1\le.52$ bound $s$ from above
and $C_0=\min(1.05,2.237s_1)$. Take
\begin{equation}\label{eq:int8}
 \Delta=.0023+\max\left\{.0021,\ \frac{.118 C_0^2}{20\cdot.795},\
 \frac{.118s_1^2}{20\cdot.95}+\frac{s_1}{120}\right\}.
\end{equation}
Indeed the far threshold costs at most $.0023$ since
$c(1-c^2/3)\le.092(1.85+c)^2$ for $c\ge0$ (use the tangent to
$c^3/3$ at $.72$). For $c\le s$ we have $t>.95$ and the middle
term in the loss bracket is at most $1/6$, giving the third entry.
For $s<c\le\sqrt5 s$ the middle term is zero and $c\le C_0$, giving the
second entry.

Finally take $c>\sqrt5 s$. The first two $K_1$ terms in the bracket
for $V$ now have nonnegative sum. Indeed for $a_0=s/c$, $b_0=r/c$ the
sign is immediate if $b_0\ge a_0$. Otherwise $a_0+b_0<1$ and
\[
 K_1(a_0+b_0)-K_1(a_0-b_0)
 =2b_0[(b_0^2-1+5a_0^2)^2+4a_0^2(1-5a_0^2)] .
\]
The remaining loss for $V$ occurs at $r>u$. Since $\E r^2=3t^2$ and
$r^{-1}\one_{\{r>u\}}\le r^2/u^3$, it costs at most
\[
 \frac{3\cdot.287 c^2 t^2}{40 u^3}
 \le \frac{3\cdot.287}{40}\left(\frac1{4(1.85)}-\frac{1.85}{48}\right)<.0021 .
\]
For the inequality use $u\ge\max(1.85,2c)$. Below $c=1.85/2$ the
numerator increases, and above it $(1-c^2/3)/c$ decreases. This proves
\eqref{eq:int8} suffices for \eqref{eq:int3}.

\subsection{Common tangent in a rectangle}

Reflect so the normal is nonnegative. Parametrize the first two coordinates by
$x_1=(z-S)/(u+s)$ and $x_2=(-z-S)/d$.
Then $z$ ranges over an interval of half-length $\ell(Y)$ and midpoint $-\operatorname{sgn} S\min(Y,s)$ wherever the length is positive. Shear by adding $aS$ to $z$. In these linear coordinates the body has volume $2^n p$ for $p=\E\ell(Y)$, and the scaled variance (meaning three times the variance) in the sheared coordinate equals
\[
 J/p,\qquad J=\E[\ell(Y)^3+3\ell(Y)(\min(Y,s)-aY)^2].
\]
The scaled variance along the unit direction of $S$ in the residual block equals $V_2/p$, where $V_2=\E[Y^2\ell(Y)]$. The normalized residual trace deficit is $-\E[W\ell(Y)]/p$. Therefore by Hadamard in this basis and the log trace estimate on the remaining directions,
\[
 pG(K)\ge -\E[W\ell(Y)]+2p\log p-p\log(J/p)+p[-\log(V_2/p)-1+V_2/p].
\]
$G$ is invariant under these linear changes of variables. For real $\alpha$, $\beta>0$, $\kappa\ge0$ put $p_*=\exp((\alpha-3)/2)/\sqrt{\beta(1+\kappa)}$. Use the tangents at $p_*,1/\beta,1/(1+\kappa)$ respectively and \eqref{eq:int3}. We get
\begin{equation}\label{eq:int4}
 pG(K)\ge F(s,d)-2p_*-\Delta,\qquad
 F(s,d)=\E M(Y;s,d),
\end{equation}
\[
 M(y;s,d)=.4y\one_{s<y\le u}+
 \ell(y)[\alpha-\beta\ell(y)^2-3\beta(\min(y,s)-ay)^2-\kappa y^2].
\]
We will hold $\alpha,\beta,\kappa,a$ and the law of $Y$ fixed over each rectangle. Bounds on $F$ at other points in the rectangle need no feasibility of the section parameters at those points.

\subsection{Interpolation in the two parameters}

Let $f$ be the density of $Y$ on the positive axis. It is nonincreasing and $f\le.817$ by Ball. We use
\begin{equation}\label{eq:int5}
 |f'|\le1\quad(c\le1.05),\qquad
 f(v)\le.8 e^{-v^2/2}+.05,\quad |f'(v)|\le.61\quad(c\le.8).
\end{equation}
For completeness, for cap $l=1.05$ or $.8$ the characteristic function $\phi$ of $S$ is the sinc product with all lengths at most $l$ and sum of squared lengths three. As in Section~\ref{sec:slab} up to $b=\pi/l$ it lies in $[0,\gamma]$ with $\gamma(t)=e^{-t^2/2}$, and afterwards
\[
 |\phi(t)|\le\max(4.5,lt)^{-j},\qquad j=3/l^2,\qquad
 \int_b^\infty t|\phi(t)|\,dt\le
 \frac{4.5^{-j}}{l^2}\left(\frac{4.5^2-\pi^2}2+\frac{4.5^2}{j-2}\right).
\]
The last bound is below $.52$ and $.018$ respectively. For instance use $\pi>3.1415$ and $4.5^{-400/147}<.017$, $4.5^{-75/16}<.00087$ by integer powers. Thus Fourier inversion gives a continuously differentiable density on the positive axis with $|f'|\le(2/\pi)(1+.52)<1$.

For $l=.8$ set $m=l^2/3$. On the central interval we have
\[
 0\le\gamma-\phi\le\gamma(mt^4/20+m^2 t^6/60)\qquad (0\le t\le b).
\]
To verify this, for $|x|\le\pi$ use
\[
 0\le 1-e^{x^2/6}\operatorname{sinc}x\le x^4/180+x^6/1620
\]
and sum the individual losses, since all normalized factors lie in $[0,1]$. For the scalar bound let $\psi(x)=e^{x^2/6}\operatorname{sinc}x$. Differentiating for $0<x<\pi$ gives
\[
 -\psi'(x)=\frac{e^{x^2/6}}{3x^2}\int_0^x v(\sin v-v\cos v)\,dv
 \le\frac{x^3}{45} e^{x^2/6}(1-x^2/14+x^4/504).
\]
Use $\sin v-v\cos v=\int_0^v w\sin w\,dw$ and the degree-five upper sine polynomial. The function $e^{y/6}(1-y/14+y^2/504)$ is convex on $[0,10]$ by differentiation, and bounded there by $1+y/6$ by comparing endpoints. Integrating proves the scalar bound.

Hence the integrals on this interval of $\gamma-\phi$ and $t(\gamma-\phi)$ are bounded above by
$\sqrt{\pi/2}(.15m+.25m^2)$ and $.4m+.8m^2$ by Gaussian moments. Beyond $b$ the error integrals cost at most $(.018+.0005)/b$ and $.018+.0005$, respectively, since $\gamma(b)<.0005$. Multiply both totals by $2/\pi$ to get uniform errors below $.05$ and $.10$ from the absolute normal density and its derivative. The absolute normal density is at most $.8 e^{-v^2/2}$ and its derivative has magnitude at most $.49$, giving \eqref{eq:int5}.

Write the rectangle as $[s_0,s_1]\times[d_0,d_1]$ with  $0\le s_0<s_1\le1.79<1.85\le d_0<d_1$ and $0\le a\le1$. Use bounds $f(s)\le D$, $|f'(s)|\le D_1$ throughout. On rectangles with $s_1\le.8$ take $D=.817$, $D_1=1$. On rectangles with $s_0\ge.8$ we will only require $c\le.8$ and take $D=.8e^{-s_0^2/2}+.05$, $D_1=.61$. Put $u_0=s_0+d_0$, $L=3(\alpha+.4)/u_0^3$ with $\alpha>0$. Then
\begin{equation}\label{eq:int6}
 \begin{aligned}
 \partial_{dd}F&\le L-6\beta(d_0-1),\\
 \partial_{ss}F&\le L+.4s_1D_1+
 D[3\beta(d_1+(1-a)s_1)^2+\kappa s_1^2-\alpha-.4]_+ .
 \end{aligned}
\end{equation}
To check this, in the open interval $s<y<u$, differentiating $M$ in $s$ at fixed $d$ gives
\[
 M_s=\alpha-3\beta(u+s-(1+a)y)^2-\kappa y^2,\qquad
 M_{ss}=-12\beta(u+s-(1+a)y).
\]
Below $s$ these derivatives vanish. The integral of $M_{ss}$ against $f$ on $[s,u]$ is nonpositive, since $f$ decreases and the mean on this interval is at most $(s+u)/2$ when the mass is positive. For the $d$ derivative $M_{dd}=-6\beta\ell$ in both open pieces below $u$, and $\E\ell\ge d-\E Y\ge d-1$. The interface contributions for either second derivative at $u$ are
\[
 [\alpha+.4-3\beta(s-au)^2-\kappa u^2] f(u)+.4u f'(u)\le L
\]
using $f(u)\le3/u^3$ by monotonicity and $\E Y^2=1$. The additional lower interface for $\partial_{ss}$ contributes
\[
 [3\beta(d+(1-a)s)^2+\kappa s^2-\alpha-.4]f(s)-.4s f'(s),
\]
including the derivative of the jump $-.4s f(s)$ in the first derivative formula. These are ordinary Leibniz differentiations of the two integrals for $F$. This proves \eqref{eq:int6}.

Let $L_s,L_d$ be the upper bounds in \eqref{eq:int6}, taking the positive part also for $L_d$. Applying the chord lower estimate for a function with bounded upper second derivative in each coordinate in turn yields
\begin{equation}\label{eq:int7}
 F(s,d)\ \ge\ \min_{\text{four corners}} F-
 \frac{L_s(s_1-s_0)^2+L_d(d_1-d_0)^2}{8}.
\end{equation}
This only requires the separate upper bounds. The chord estimate follows by subtracting a quadratic to make each function concave.

\subsection{Rational feasibility at the corners}

The parameters in Appendix~\ref{app:intervaldata} specify 72 upper and 114 lower rectangles. Check coverage as follows. For each integer $0\le i<179$, $185\le j<500$ with $i+j<500$, the closed square of side $.01$ starting at $(i,j)/100$ lies in a listed rectangle of the corresponding band. No rectangle straddles $.52$ or $.8$. This covers the boundaries by closure, using the band on the left at $s=.8$ for $c>.8$. At the corners we keep the same law of $Y$, even if the original ordering would fail there. Thus on the lower band we can take $l=\min(1.05,d_1/2)$ in the frequency bounds, and on the upper band take $l=1.05$ or $.8$ according as $s_1\le.8$ or $s_0\ge.8$.

Here are the complete linear programs. For each corner, independently, put
\[
 I(r)=\int_0^{\min(r,u)}M(y;s,d)\,dy .
\]
Integrate the two cubic polynomials on $[0,s]$ and $[s,u]$ with continuity of $I$ at the knots. Take frequencies $\omega=k/20$ with the following sets of integers
\[
 \begin{aligned}
 \text{upper band}\quad & k=16,21,\ldots,121,\ 140,160,\\
 \text{lower band}\quad & k=14,16,\ldots,120,\ 130,140,\ldots,200 .
 \end{aligned}
\]
Use variables $p_0,p_2$ unrestricted, $q,p_1,p_3,p_4\ge0$, with $p_1=p_3=0$ on the upper band. For each frequency use $v_\omega^+,v_\omega^-\ge0$, putting $v_\omega=v_\omega^+-v_\omega^-$ and $w_\omega=v_\omega^++v_\omega^-$. Require
\begin{equation}\label{eq:int9}
 \begin{aligned}
 B(r)&=-p_0-p_1 r+p_2 r^2+p_3 r^3+p_4 r^4,\\
 P(r)&=I(r)+q+rB(r)-\sum_\omega v_\omega\sin(\omega r)/\omega \ \ge0 .
 \end{aligned}
\end{equation}
For the sphere radius $R$ of $S$ from \eqref{eq:five}, $Y\mid R$ is uniform on $[0,R]$. Divide by $R$ and integrate. Using the five moments and $\phi(\omega)=\E\operatorname{sinc}(\omega R)$, the resulting lower bound for $F$ is
\begin{equation}\label{eq:int10}
 p_0+1.5957p_1-3p_2-6.3831p_3-15p_4-.8165q
 +\sum_\omega(v_\omega^+L_\omega-v_\omega^-U_\omega) .
\end{equation}
Here $L_\omega,U_\omega$ enclose $\phi(\omega)$. Require \eqref{eq:int10} to exceed $2p_*+\Delta$ plus the loss in \eqref{eq:int7} by at least $.0003$.

For $\omega l<3.14$ the lower and upper bounds are $\operatorname{sinc}(\omega l)^{3/l^2}$ and $e^{-\omega^2/2}$ by monotonicity of $-\log(\operatorname{sinc}x)/x^2$ up to $\pi$ from the sine product. Otherwise use plus and minus $\max(4.5,\omega l)^{-3/l^2}$ by the same envelope as for \eqref{eq:int5}, since $(\omega l)^2/6\ge\log\max(4.5,\omega l)$. For rational bounds use the following conventions.

\begin{enumerate}
\item Round the final characteristic function bounds outwards on a grid of step $10^{-12}$. For $0\le x\le32$ bound $e^x$ by summing through degree 35 at $v=x/8$, adding $v^{36}/(36!(1-v/37))$ for the upper bound, then raising to the eighth power. Take reciprocals for negative exponents. Keep these bounds as exact rationals during bisection and in the density bound. For $p_*$ use an upper bound on $p_*^2$, take the integer square root after multiplication by $10^{24}$ and flooring, add one and divide by $10^{12}$. Use the lower exponential bound in the denominator of $.8/e^{s_0^2/2}+.05$ in \eqref{eq:int6}.
\item For a lower sinc use the degree 26 lower Taylor polynomial, rounded down on the $10^{-12}$ grid before exponentiation. On the upper band enclose rational powers of rational numbers by integer comparisons on the grid after raising to the denominator of the exponent. On the lower band for base $b$ enclose the rate $\lambda$ with $b\exp(\lambda l^2/3)=1$ by bisection on multiples of $10^{-7}$ between zero and 32. Use the preceding exponential bounds, stopping at consecutive nodes or if the comparison is inconclusive. Bound $e^{-\lambda}$ outwards. This applies also to $b=1/\max(4.5,\omega l)$.
\end{enumerate}

For $r\ge8$ impose
\[
 p_2+12p_3+128p_4\ge p_1/16,\quad B(8)\ge0,\quad
 I(8)+q+8 B(8)\ge\sum_\omega w_\omega/\omega .
\]
Then $B'(r)/r\ge0$ in the tail, proving \eqref{eq:int9} there. For $0\le r\le8$ use a uniform grid of step $1/800$. Treat the pieces ending at $s,u,8$ separately. If $I(r)=\sum_j b_j r^j$ on a piece ending at $b$, use
\[
 L_R=2p_1+48|p_2|+768p_3+10240p_4+
 \sum_\omega \omega w_\omega+\sum_{j\ge2}j(j-1)|b_j|b^{j-2}.
\]
Replace $|p_2|$ by an auxiliary variable bounding both signs. This bounds $|P''|$ on the piece. At every node require the lower enclosure of $P$ to exceed $L_R/(8\cdot800^2)$ by at least $.0001$. In the sine terms use the upper bound with $v_\omega^+$ and the lower with $v_\omega^-$. Use the Taylor polynomials of degrees 221 above and 223 below on the upper band, and 301 above and 303 below on the lower band. These global bounds follow by successive integration starting from $\cos x\le1$. Round each sine outwards on the same $10^{-12}$ grid. The endpoints of the pieces are grid nodes. The interpolation error bound proves \eqref{eq:int9}.

These specifications use only the eight integers per rectangle in the appendix. To reproduce, one can maximize \eqref{eq:int10} under the other linear constraints, round a feasible solution with slack to multiples of $10^{-9}$ and check the inequalities in rational arithmetic. In all 744 programs we obtained rational solutions. The margins below are from these particular solutions, rounded down. Only feasibility with the specified margins matters, and different solutions can give different excesses. In units of $10^{-12}$ the minimum excesses before requiring the indicated $.0003$ and $.0001$ margins were respectively $509403138$ and $566164701$ on the upper band, and $377345216$ and $610143464$ on the lower band. The inequalities \eqref{eq:int7} and \eqref{eq:int4} now give strict positivity on the stated region.

\section{When three large coordinates remain}\label{sec:large}

\begin{proposition}\label{prop:large}
Suppose the cut is active, $c>.8$, and either $c>1.05$ or $s>.8$. If
\[
 u<5,\quad d^2>24/7,\quad s<25/14,\quad A^2<2(B^2+3\sigma^2),
\]
then $G(K)>0$.
\end{proposition}

We divide all lengths by $C$ and put
\[
 b=B/C,\quad a=(A-B)/C,\quad l=b+a,\quad
 Z=\sum_{i\ge4}d_i U_i,\quad d_i=|a_i|/C,\quad t^2=\E Z^2,\quad L=1+3t^2 .
\]
Here $U_i$ and two more variables $X,Y$ are independent uniforms on $[-1,1]$. Thus $c=\sqrt{3/L}$, $s=ac$, $d=2bc$. In this section $b$ is at least one. It is the reciprocal of the $b$ in Section~\ref{sec:tails}.
By Proposition~\ref{prop:triangle} we may assume $t>1/3$, and $t>1/2$ if $a\ge1$.

\subsection{A scalar function of the radius}
Let $E=\{|bX+Y+Z|>l\}$ and $p=1-\Prb(E)$. Put
\[
 Q=b^2+1+3t^2,\qquad H=\frac{3(bX+Y+Z)^2}Q-1,\qquad
 T=3X^2+3Y^2+Z^2/t^2-3 .
\]
In the three-dimensional space of the two coordinate directions and the direction of $Z$, choose an orthonormal basis starting with the direction of $bX+Y+Z$. Its centered scaled square is $H$, and the three centered scaled squares sum to $T$. Assign gains $e+g,e,e$ in this basis. With $W_U=\sum_{i\ge4}(3U_i^2-1)$, \eqref{eq:tan} gives
\begin{align}
 pG(K)&\ge K_*p-2p_*+\E[(3X^2+3Y^2-2+W_U+gH+eT)\one_E],\label{eq:threeaxis}\\
 K_*&\le 2+\log(p_*^2(1+e+g)(1+e)^2)-g-3e .\notag
\end{align}
All three factors $p_*,1+e+g,1+e$ must be positive.

For $(i,j)$ running over pairs of signs define $v=a+b(1-i)-j$. The conditional probability of the positive cap given $Z$ is
$\sum_{i,j}ij(Z-v)_+^2/(8b)$.
Indeed in the variables $\alpha=b(1-X)$ and $\beta=1-Y$ the domain is a triangle clipped at $2b$ and $2$. Subtract the two triangles beyond the sides and add their intersection. In each translated triangle of side $w=(Z-v)_+$, one has $X=i-\alpha/b$ and $Y=j-\beta$ with the variables now measured from the translated vertex. Each of $\alpha,\beta,w-\alpha-\beta$ has mean $w/3$ and second moment $w^2/6$. On the triangle of positive side, $bX+Y+Z=l+w-\alpha-\beta$.

By reflection and \eqref{eq:traceerror},
\[
 4b\E[W_U\one_E]\ge .8\sum_{i,j}ij\,\E[Z(Z-v)_+]-D .
\]
The two negative signs multiply nonpositive discrepancies, and the negative argument if present gives a nonnegative discrepancy. Thus on any box $[b_0,b_1]\times[a_0,a_1]\times[t_0,t_1]$ it suffices to take
\begin{equation}\label{eq:threecost}
 10D\ge
 \max\{1/3,(1-(a_0-1)_+^2)_+^2\}
 \min\{1/2,.40825(a_1-1)_+/t_0\}+
 \frac{t_1^2}{2(a_0+2b_0+1)^2}.
\end{equation}
Here $d_i\le1$, and the last threshold is at least three.

Use the random radius $R$ of Section~\ref{sec:setup} for the sum $Z$. Set
\[
 M_k(r,v)=\frac{(r-v)_+^{k+1}-(-r-v)_+^{k+1}}{2(k+1)}
 =r\E[(Z-v)_+^k\mid R=r]\qquad(1\le k\le4).
\]
Substituting the triangle moments in \eqref{eq:threeaxis} gives
\begin{equation}\label{eq:threepoly}
 4b\,pG(K)\ge\E[P(R)/R],\qquad
 P(r)=(4b(K_*-2p_*)-D)r+\sum_{i,j}ij\sum_{k=1}^4 h_k M_k(r,v),
\end{equation}
where at each corner
\[
 \begin{aligned}
 h_1&=.8v,\\
 h_2&=4.8-K_*+g(3l^2/Q-1)+e(3+v^2/t^2),\\
 h_3&=-2(1+e)(i/b+j)+2gl/Q+2ev/t^2,\\
 h_4&=(1+e)(1+b^{-2})/2+g/(2Q)+e/t^2 .
 \end{aligned}
\]
For example the residual trace supplies $.8v M_1+.8M_2$, and the term in $Z^2$ in $T$ gives $(v^2 M_2+2vM_3+M_4)/t^2$.

\subsection{Finite verification by linear inequalities}
Write
\[
 m(x)=(1/x-.8165,\ 1.5957-x,\ x^2-3,\ x^3-6.3831,\ x^4-15).
\]
By \eqref{eq:five}, $\E m(R/t)$ is nonpositive entrywise with third entry zero. For any vector $y$ with nonnegative entries except for the unrestricted third entry, a sufficient test for strictness is therefore
\begin{equation}\label{eq:witness}
 b^2Qt^4\big[P(r)+4br\, y\cdot m(r/t)\big]>0
 \qquad (r>0).
\end{equation}
Indeed divide by $b^2Qt^4r$ before averaging. This reduces the question to positivity of polynomials that are affine in the unknowns $p_*,g,e,K_*,D,y$.

Here are the linear tests and the subdivision algorithm in full. All decimals denote rationals. Write $L_-=1+3t_0^2$, $L_+=1+3t_1^2$. Use the following three initial boxes.
\[
\begin{array}{c|ccc|c}
 & b&a&t&\text{restriction}\\\hline
 1 &[1,3]&[7/16,1]&[21/64,71/64]& e=0\\
 2 &[1,3]&[1,37/16]&[21/64,71/64]& e=0\\
 3 &[1,5/2]&[0,1/2]&[21/64,49/64]&\text{none}
\end{array}
\]
In all three discard a box when $3(2b_0+a_0)^2\ge25 L_+$. In the first two also discard when any of
\[
\begin{gathered}
 2L_-\ge7b_1^2,\qquad 11a_1^2\le L_-,\qquad 588a_0^2\ge625L_+,\qquad
 (a_0\ge1,\ 3t_1^2\le.635),\\
 (441 L_-\ge1200,\ 3a_1^2\le.64 L_-),\qquad
 \min_{b\in\{b_0,b_1\}}((a_0+b)^2-2(b^2+L_+))\ge0
\end{gathered}
\]
holds. The last test uses concavity in $b$. Except for $11a_1^2\le L_-$ these exclusions follow directly from the hypotheses and the reduction on $t$. Indeed $441L_-\ge1200$ and $3a_1^2\le.64L_-$ give $c\le1.05$ and $s\le.8$. The first two initial boxes suffice whenever $a\ge7/16$ and $11a^2>L$, since $c>.8$, $2b+a<5/c$ and $a<(25/14)/c$. Otherwise $s\le.8$ by $c\le\sqrt3$, hence $c>1.05$. Thus $t^2<1/1.05^2-1/3$, $b<5/(2\cdot1.05)$ and $a\le\max(7/16,\sqrt{3/11}/1.05)<1/2$. This is covered by the third initial box.

On each retained box seek common values satisfying \eqref{eq:threecost}, the sign constraints on $y$ and the following rational sufficient conditions for \eqref{eq:threeaxis}. Require each $x=p_*,1+e+g,1+e$ to lie in $[1/2,8]$ and introduce a separate variable $l_x$ for each of these three factors. Require
\[
 K_*\le 2+2l_{p_*}+l_{1+e+g}+2l_{1+e}-g-3e .
\]
At each multiple $q$ of $1/8192$ in $[1/2,8]$, put $w=(q-1)/(q+1)$ and impose
\[
 l_x\le 2\sum_{j=1,3,\ldots,127}w^j/j
       -\frac{2|w|^{129}}{129(1-w^2)}+\frac{x-q}{q}-10^{-8}.
\]
The first two terms approximate $\log q$ from below within $10^{-12}$ by the series and $|w|\le7/9$. The nearest node gives $l_x\le\log x$ since $|(\log x)''|\le4$ and $2/16384^2<10^{-8}$. Conversely $l_x=\log x-1.0001\cdot10^{-8}$ satisfies every inequality by concavity.

For \eqref{eq:witness} take the five successive radial pieces with endpoints
\[
 0,\quad |a-1|,\quad a+1,\quad a+2b-1,\quad a+2b+1,\quad +\infty .
\]
On each finite piece use the left endpoint plus $z$ times the width for $r$. On the last piece use the left endpoint plus $z$. The resulting polynomials in $(b,a,t,z)$ have separate degrees at most $(10,5,7,5)$. In particular the term $4b^3Qr^5$ from the fourth moment can have degree ten in $b$. On each finite piece require strictly positive Bernstein coefficients on the box times each quarter of $[0,1]$ in $z$. On the final piece take ordinary power coefficients in $z$ and require their Bernstein coefficients on the box to be nonnegative, strictly positive for the constant in $z$. These tests suffice by positivity of the basis. One may convert by the integer-node rule in Section~\ref{sec:tails}, extrapolating the selected polynomial even where the positive parts would change formula. In the power coordinate use ordinary polynomial interpolation.

To check strict linear inequalities one can replace each rightward strict gap by a common margin $\epsilon$ and maximize it subject to $0\le\epsilon\le1$. A positive optimum suffices. One may start with a subset of the inequalities, solve and add violated inequalities until the rational point satisfies all constraints or the subset already fails. This terminates since the lists are finite. For the logarithms, it also suffices to check the displayed bound on $K_*$ with the true logarithms and slack greater than $5.001\cdot10^{-8}$, using a rational lower bound from the same series. This implies feasibility of all the logarithm inequalities.

Accept a feasible box. Otherwise bisect the side with largest width divided by $2,1,3/4$ respectively, breaking ties in the listed order, and test both children. The test succeeds if no branch needs more than 24 bisections. It suffices to exhibit feasible solutions, so one may bisect early or verify a finite radial piece on halves instead of quarters. Our run used $106$, $278$ and $229$ feasible boxes respectively. Other choices in the subdivision can give other counts. For each the coefficients and endpoint comparisons were checked by exact arithmetic. The slack in the logarithm inequality with the true logarithms exceeded $10^{-7}$, enough for the rational constraints above. Thus all the retained parameters satisfy \eqref{eq:witness}, proving Proposition~\ref{prop:large}.

\appendix

\section{Parameters for the interval tests}\label{app:intervaldata}
Each row contains two rectangles, each given by $(s_0,s_1,d_0,d_1,\alpha,\beta,\kappa,a)$, with the four
endpoints multiplied by $100$ and the remaining entries by $10^6$.
Within each band read down the left half first.
See Section~\ref{sec:interval} for the rational feasibility problems.
\par\smallskip
\noindent\textbf{Upper band, $0.52\le s\le1.79$.}
{\fontsize{6.6}{8.4}\selectfont
\par\nopagebreak\smallskip\noindent\setlength{\tabcolsep}{4.2pt}\begin{tabular}{@{}*{8}{r}@{\hspace{2.2em}}*{8}{r}@{}}
\toprule
$s_0$ & $s_1$ & $d_0$ & $d_1$ & $\alpha$ & $\beta$ & $\kappa$ & $a$ & $s_0$ & $s_1$ & $d_0$ & $d_1$ & $\alpha$ & $\beta$ & $\kappa$ & $a$ \\
\midrule
52 & 59 & 185 & 193 & 3294419 & 331566 & 724869 & 543390 & 110 & 140 & 201 & 217 & 3138286 & 237382 & 222701 & 851572 \\
59 & 66 & 185 & 193 & 3279389 & 323739 & 657106 & 590582 & 110 & 140 & 217 & 233 & 3129820 & 204851 & 203627 & 846332 \\
52 & 66 & 193 & 201 & 3277263 & 301430 & 646675 & 560406 & 110 & 140 & 233 & 250 & 3122123 & 177806 & 186880 & 841678 \\
66 & 80 & 185 & 193 & 3256740 & 314215 & 565259 & 653722 & 110 & 140 & 250 & 266 & 3115319 & 155758 & 172547 & 837662 \\
66 & 80 & 193 & 201 & 3248086 & 289289 & 531814 & 647195 & 110 & 140 & 266 & 283 & 3109270 & 137549 & 160182 & 834178 \\
52 & 66 & 201 & 209 & 3268085 & 278290 & 607252 & 553879 & 110 & 140 & 283 & 299 & 3103861 & 122341 & 149430 & 831139 \\
52 & 66 & 209 & 217 & 3259376 & 257653 & 571559 & 547885 & 110 & 140 & 299 & 316 & 3098995 & 109510 & 140010 & 828470 \\
66 & 80 & 201 & 217 & 3235960 & 257025 & 487318 & 638359 & 110 & 140 & 316 & 349 & 3092484 & 93583 & 127783 & 825002 \\
52 & 66 & 217 & 233 & 3247159 & 230650 & 524112 & 539794 & 110 & 140 & 349 & 382 & 3085159 & 77355 & 114565 & 821248 \\
66 & 80 & 217 & 233 & 3221301 & 221642 & 436925 & 628145 & 110 & 140 & 382 & 415 & 3078955 & 64994 & 103821 & 818196 \\
52 & 66 & 233 & 250 & 3231930 & 199795 & 468891 & 530203 & 140 & 160 & 185 & 201 & 3106010 & 273868 & 159043 & 911984 \\
66 & 80 & 233 & 250 & 3207842 & 192171 & 393652 & 619207 & 140 & 160 & 201 & 217 & 3099071 & 233602 & 145327 & 908169 \\
52 & 66 & 250 & 266 & 3218364 & 174611 & 423043 & 522107 & 140 & 160 & 217 & 233 & 3092989 & 201584 & 133635 & 904874 \\
66 & 80 & 250 & 266 & 3195886 & 168116 & 357432 & 611616 & 140 & 160 & 233 & 250 & 3087473 & 174981 & 123304 & 901937 \\
52 & 80 & 266 & 283 & 3195814 & 150815 & 355121 & 561827 & 140 & 160 & 250 & 266 & 3082601 & 153302 & 114402 & 899391 \\
52 & 80 & 283 & 299 & 3185686 & 133860 & 326034 & 556080 & 140 & 160 & 266 & 283 & 3078269 & 135405 & 106671 & 897170 \\
52 & 80 & 299 & 316 & 3176616 & 119563 & 301150 & 551136 & 140 & 160 & 283 & 299 & 3074394 & 120460 & 99903 & 895222 \\
52 & 80 & 316 & 349 & 3164563 & 101838 & 269746 & 544867 & 140 & 160 & 299 & 316 & 3070903 & 107852 & 93934 & 893502 \\
52 & 80 & 349 & 382 & 3151144 & 83821 & 236972 & 538304 & 140 & 160 & 316 & 349 & 3066227 & 92203 & 86131 & 891251 \\
52 & 80 & 382 & 415 & 3139895 & 70141 & 211251 & 533145 & 140 & 160 & 349 & 382 & 3060959 & 76257 & 77617 & 888794 \\
52 & 80 & 415 & 448 & 3130298 & 59523 & 190555 & 528992 & 160 & 169 & 185 & 201 & 3085237 & 272264 & 121705 & 934510 \\
80 & 95 & 185 & 201 & 3221805 & 291972 & 443088 & 724442 & 169 & 179 & 185 & 193 & 3074444 & 283068 & 103716 & 947057 \\
95 & 110 & 185 & 201 & 3191051 & 285055 & 352361 & 786712 & 169 & 179 & 193 & 201 & 3071854 & 260570 & 99184 & 945829 \\
80 & 95 & 201 & 217 & 3207414 & 249074 & 396826 & 713986 & 160 & 169 & 201 & 217 & 3079626 & 232218 & 111502 & 931693 \\
95 & 110 & 201 & 217 & 3178659 & 243191 & 317595 & 778064 & 169 & 179 & 201 & 209 & 3069438 & 240648 & 95003 & 944689 \\
80 & 110 & 217 & 233 & 3181031 & 212152 & 321854 & 739523 & 169 & 179 & 209 & 217 & 3067182 & 222923 & 91140 & 943630 \\
80 & 110 & 233 & 250 & 3170189 & 184080 & 292657 & 732315 & 160 & 169 & 217 & 233 & 3074718 & 200384 & 102783 & 929258 \\
80 & 110 & 250 & 266 & 3160585 & 161178 & 267951 & 726146 & 169 & 179 & 217 & 233 & 3064066 & 199788 & 85873 & 942178 \\
80 & 110 & 266 & 283 & 3152047 & 142256 & 246876 & 720841 & 160 & 169 & 233 & 250 & 3070270 & 173939 & 95058 & 927084 \\
80 & 110 & 283 & 316 & 3140806 & 119304 & 220381 & 714130 & 169 & 179 & 233 & 250 & 3060241 & 173422 & 79519 & 940415 \\
80 & 110 & 316 & 349 & 3128443 & 96561 & 192885 & 707132 & 160 & 179 & 250 & 266 & 3061238 & 152144 & 80572 & 932690 \\
80 & 110 & 349 & 382 & 3118208 & 79705 & 171435 & 701661 & 160 & 179 & 266 & 283 & 3058012 & 134391 & 75312 & 931209 \\
80 & 110 & 382 & 415 & 3109571 & 66878 & 154265 & 697278 & 160 & 179 & 283 & 299 & 3055124 & 119567 & 70690 & 929905 \\
80 & 110 & 415 & 448 & 3102163 & 56896 & 140218 & 693691 & 160 & 179 & 299 & 316 & 3052522 & 107063 & 66599 & 928750 \\
110 & 125 & 185 & 201 & 3161792 & 280152 & 277446 & 836658 & 160 & 179 & 316 & 332 & 3050166 & 96419 & 62954 & 927720 \\
125 & 140 & 185 & 201 & 3134583 & 276672 & 216106 & 876325 & 160 & 179 & 332 & 349 & 3048020 & 87285 & 59686 & 926797 \\
\bottomrule
\end{tabular}\par
}
\noindent\textbf{Lower band, $0\le s\le0.52$.}
{\fontsize{6.6}{8.4}\selectfont
\par\nopagebreak\smallskip\noindent\setlength{\tabcolsep}{4.2pt}\begin{tabular}{@{}*{8}{r}@{\hspace{2.2em}}*{8}{r}@{}}
\toprule
$s_0$ & $s_1$ & $d_0$ & $d_1$ & $\alpha$ & $\beta$ & $\kappa$ & $a$ & $s_0$ & $s_1$ & $d_0$ & $d_1$ & $\alpha$ & $\beta$ & $\kappa$ & $a$ \\
\midrule
0 & 3 & 185 & 187 & 3405483 & 495488 & 1499179 & 18964 & 6 & 13 & 224 & 233 & 3327523 & 292046 & 892860 & 103676 \\
0 & 3 & 187 & 189 & 3402123 & 483970 & 1465088 & 18829 & 0 & 6 & 233 & 243 & 3324202 & 282338 & 873228 & 32618 \\
3 & 6 & 185 & 189 & 3398619 & 473642 & 1430589 & 56048 & 6 & 13 & 233 & 243 & 3315028 & 267148 & 822042 & 101629 \\
0 & 3 & 189 & 191 & 3398784 & 472825 & 1432122 & 18697 & 13 & 19 & 224 & 233 & 3317489 & 277594 & 836121 & 171260 \\
0 & 3 & 191 & 194 & 3394639 & 459393 & 1392422 & 18538 & 19 & 26 & 224 & 233 & 3307095 & 265385 & 781140 & 235836 \\
3 & 6 & 189 & 191 & 3393651 & 457541 & 1383212 & 55476 & 13 & 26 & 233 & 243 & 3300182 & 248249 & 745464 & 202779 \\
3 & 6 & 191 & 194 & 3389550 & 444704 & 1345473 & 55017 & 0 & 6 & 243 & 253 & 3311284 & 257445 & 801566 & 31958 \\
6 & 9 & 185 & 189 & 3393324 & 459083 & 1380287 & 92318 & 6 & 13 & 243 & 253 & 3302605 & 244061 & 756703 & 99707 \\
9 & 13 & 185 & 189 & 3387008 & 443744 & 1323041 & 133482 & 0 & 13 & 253 & 263 & 3294748 & 228929 & 717590 & 67488 \\
6 & 9 & 189 & 194 & 3385969 & 436205 & 1313623 & 90963 & 13 & 26 & 243 & 253 & 3288532 & 227314 & 689091 & 199353 \\
9 & 13 & 189 & 194 & 3379750 & 421881 & 1260335 & 131597 & 13 & 26 & 253 & 263 & 3277602 & 208805 & 639429 & 196292 \\
0 & 3 & 194 & 196 & 3390531 & 446492 & 1354323 & 18383 & 0 & 13 & 263 & 272 & 3284107 & 211197 & 667514 & 66452 \\
0 & 1 & 196 & 199 & 3388100 & 438914 & 1332351 & 6098 & 0 & 13 & 272 & 282 & 3274101 & 195355 & 623030 & 65521 \\
1 & 3 & 196 & 199 & 3385632 & 431740 & 1310467 & 24271 & 13 & 26 & 263 & 282 & 3262979 & 185577 & 577401 & 192412 \\
3 & 6 & 194 & 196 & 3385485 & 432368 & 1309235 & 54572 & 0 & 13 & 282 & 302 & 3259533 & 173594 & 562372 & 64235 \\
3 & 6 & 196 & 199 & 3381457 & 420507 & 1274422 & 54141 & 13 & 26 & 282 & 302 & 3245433 & 159776 & 508968 & 188062 \\
0 & 3 & 199 & 201 & 3382422 & 422173 & 1282603 & 18089 & 0 & 13 & 302 & 322 & 3242262 & 149609 & 496167 & 62811 \\
0 & 1 & 201 & 204 & 3380037 & 415168 & 1262326 & 6002 & 13 & 26 & 302 & 322 & 3229689 & 138346 & 452546 & 184425 \\
1 & 3 & 201 & 204 & 3377615 & 408528 & 1242117 & 23893 & 0 & 13 & 322 & 342 & 3227164 & 130108 & 442860 & 61650 \\
3 & 6 & 199 & 201 & 3377468 & 409098 & 1240967 & 53724 & 13 & 26 & 322 & 342 & 3215910 & 120828 & 406685 & 181441 \\
3 & 6 & 201 & 204 & 3373518 & 398119 & 1208802 & 53320 & 0 & 26 & 342 & 361 & 3209367 & 110303 & 385370 & 120494 \\
6 & 9 & 194 & 199 & 3377939 & 412622 & 1244993 & 89547 & 0 & 26 & 361 & 381 & 3198410 & 97877 & 352232 & 119034 \\
9 & 13 & 194 & 199 & 3371832 & 399326 & 1195701 & 129625 & 0 & 26 & 381 & 401 & 3188406 & 87141 & 323567 & 117768 \\
6 & 9 & 199 & 204 & 3370066 & 390793 & 1181563 & 88218 & 0 & 26 & 401 & 421 & 3179452 & 78041 & 299159 & 116688 \\
9 & 13 & 199 & 204 & 3364077 & 378433 & 1135892 & 127774 & 0 & 26 & 421 & 460 & 3167818 & 66966 & 269166 & 115360 \\
13 & 19 & 185 & 189 & 3377740 & 424489 & 1244043 & 190079 & 0 & 26 & 460 & 500 & 3154558 & 55427 & 237287 & 113948 \\
13 & 19 & 189 & 194 & 3370628 & 403859 & 1186660 & 187545 & 26 & 32 & 185 & 194 & 3348706 & 375454 & 1028885 & 322717 \\
19 & 26 & 185 & 189 & 3365292 & 403349 & 1146362 & 259689 & 32 & 39 & 185 & 194 & 3335627 & 361214 & 945570 & 383166 \\
19 & 26 & 189 & 194 & 3358384 & 384020 & 1095330 & 256491 & 26 & 32 & 194 & 204 & 3334921 & 339638 & 939905 & 315400 \\
13 & 19 & 194 & 199 & 3362880 & 382559 & 1127413 & 184891 & 32 & 39 & 194 & 204 & 3322337 & 327029 & 866543 & 375205 \\
13 & 19 & 199 & 204 & 3355301 & 362812 & 1072497 & 182398 & 39 & 45 & 185 & 194 & 3322256 & 349216 & 867557 & 439330 \\
19 & 26 & 194 & 199 & 3350871 & 364049 & 1042528 & 253138 & 45 & 52 & 185 & 194 & 3308645 & 339058 & 794704 & 491346 \\
19 & 26 & 199 & 204 & 3343534 & 345520 & 993481 & 249982 & 39 & 45 & 194 & 204 & 3309479 & 316361 & 797458 & 430996 \\
0 & 3 & 204 & 206 & 3374467 & 399673 & 1216376 & 17813 & 45 & 52 & 194 & 204 & 3296396 & 307298 & 732591 & 482870 \\
0 & 1 & 206 & 209 & 3372129 & 393187 & 1197636 & 5912 & 26 & 32 & 204 & 214 & 3321125 & 306979 & 858365 & 308535 \\
1 & 3 & 206 & 209 & 3369755 & 387031 & 1178944 & 23539 & 32 & 39 & 204 & 214 & 3309075 & 295842 & 793850 & 367716 \\
3 & 6 & 204 & 206 & 3369609 & 387549 & 1177868 & 52929 & 26 & 32 & 214 & 224 & 3308077 & 278621 & 787327 & 302424 \\
3 & 6 & 206 & 209 & 3365742 & 377370 & 1148103 & 52549 & 32 & 39 & 214 & 224 & 3296562 & 268749 & 730295 & 361034 \\
0 & 3 & 209 & 211 & 3366673 & 378822 & 1155129 & 17554 & 39 & 52 & 204 & 214 & 3290040 & 281883 & 701261 & 451443 \\
0 & 3 & 211 & 214 & 3362838 & 368967 & 1126226 & 17430 & 39 & 52 & 214 & 224 & 3278367 & 256319 & 647876 & 444312 \\
3 & 6 & 209 & 214 & 3359641 & 361849 & 1102782 & 51967 & 26 & 39 & 224 & 233 & 3290481 & 250092 & 700390 & 328939 \\
6 & 9 & 204 & 209 & 3362358 & 370554 & 1122850 & 86971 & 26 & 39 & 233 & 243 & 3279713 & 229755 & 650909 & 324011 \\
9 & 13 & 204 & 209 & 3356492 & 359047 & 1080470 & 126035 & 39 & 52 & 224 & 233 & 3267953 & 235023 & 603014 & 438223 \\
6 & 9 & 209 & 214 & 3354821 & 351759 & 1068427 & 85799 & 39 & 52 & 233 & 243 & 3258174 & 216192 & 563076 & 432729 \\
9 & 13 & 209 & 214 & 3349081 & 341032 & 1029042 & 124400 & 26 & 39 & 243 & 263 & 3264014 & 202177 & 583741 & 317208 \\
0 & 3 & 214 & 219 & 3356792 & 353933 & 1082201 & 17240 & 39 & 52 & 243 & 263 & 3243963 & 190630 & 508498 & 425112 \\
3 & 6 & 214 & 219 & 3352172 & 343682 & 1049837 & 51278 & 26 & 39 & 263 & 282 & 3245835 & 172936 & 512545 & 309860 \\
0 & 6 & 219 & 224 & 3347148 & 331446 & 1015663 & 33895 & 39 & 52 & 263 & 282 & 3227555 & 163481 & 450128 & 416832 \\
6 & 13 & 214 & 219 & 3344268 & 328436 & 996884 & 106616 & 26 & 39 & 282 & 302 & 3229921 & 149420 & 455379 & 303864 \\
6 & 13 & 219 & 224 & 3337162 & 312537 & 951370 & 105339 & 39 & 52 & 282 & 302 & 3213211 & 141602 & 402807 & 410029 \\
13 & 19 & 204 & 209 & 3347898 & 344474 & 1021528 & 180053 & 26 & 52 & 302 & 322 & 3208130 & 126352 & 385352 & 352739 \\
13 & 19 & 209 & 214 & 3340673 & 327419 & 974158 & 177846 & 26 & 52 & 322 & 342 & 3196223 & 110837 & 349467 & 348187 \\
19 & 26 & 204 & 209 & 3336378 & 328301 & 947866 & 247011 & 26 & 52 & 342 & 361 & 3185958 & 98246 & 320198 & 344458 \\
19 & 26 & 209 & 214 & 3329406 & 312275 & 905391 & 244211 & 26 & 52 & 361 & 381 & 3176806 & 87642 & 295365 & 341287 \\
13 & 19 & 214 & 224 & 3330180 & 303996 & 909189 & 174776 & 26 & 52 & 381 & 421 & 3164499 & 74339 & 263810 & 337251 \\
19 & 26 & 214 & 224 & 3319296 & 290246 & 847001 & 240311 & 26 & 52 & 421 & 460 & 3150858 & 60926 & 231240 & 333081 \\
0 & 6 & 224 & 233 & 3337168 & 309249 & 951129 & 33322 & 26 & 52 & 460 & 500 & 3139421 & 50799 & 205819 & 329825 \\
\bottomrule
\end{tabular}\par
}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}